\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,xcolor}
\usepackage[letterpaper,margin=1.12in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!40!black,citecolor=blue!40!black,urlcolor=blue!40!black]{hyperref}
\hypersetup{pdfauthor={Mengzhudong Feng},pdftitle={Equivariant virtual indices of stable pairs under crepant resolution},pdfsubject={Primary equivariant K-theoretic Donaldson--Thomas invariants},pdfkeywords={stable pairs, crepant resolution, equivariant K-theory, wall crossing}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\X}{\mathcal X}
\renewcommand{\O}{\mathcal O}
\newcommand{\vir}{\mathrm{vir}}
\newcommand{\Coh}{\operatorname{Coh}}
\newcommand{\Per}{\operatorname{Per}}

\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\RHom}{\operatorname{RHom}}
\newcommand{\PT}{\mathrm{PT}}
\newcommand{\BS}{\mathrm{BS}}
\newcommand{\DT}{\mathrm{DT}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\title[Virtual indices under crepant resolution]{Equivariant virtual indices of stable pairs under crepant resolution}
\author{Mengzhudong Feng}
\email{research@timfeng.com}
\date{}
\begin{document}
\raggedbottom
\setlength{\parskip}{1.4pt plus 0.3pt}
\begin{abstract}
We prove an equivariant $K$-theoretic refinement of the Bryan--Cadman--Young Donaldson--Thomas crepant resolution conjecture.
Let $\X$ be a hard Lefschetz Calabi--Yau three-orbifold with quasi-projective coarse space and equivariant McKay resolution $Y$.
On $Y$, Bryan--Steinberg pairs allow the cokernel of the section to have support on contracted curves.
Assume the torus-fixed schemes of orbifold stable pairs are proper in every full charge with multi-regular curve class.
Then the primary Pandharipande--Thomas series of $\X$ is rational in every curve class.
In each multi-regular curve class, the orbifold PT series and the Bryan--Steinberg series on $Y$ are expansions of a single rational function in their respective chambers.
When the torus preserves the volume form, the common function is defined over $\mathbb Q$.
If the torus-fixed locus of the coarse space is also proper, the two expansions give the corresponding components of the reduced Donaldson--Thomas series on $\X$ and $Y$.
\end{abstract}
\maketitle
\begingroup
\small
\setlength{\parskip}{0pt}
\renewcommand{\tocsubsection}[3]{\hspace*{1em}\tocsection{#1}{#2}{#3}}
\hypersetup{linktoc=all}
\pdfbookmark[1]{Contents}{contents}
\tableofcontents
\endgroup

\section{Stable pairs across a crepant resolution}

The section of a Pandharipande--Thomas (PT) pair generates its target away
from finitely many points of its support. On a three-orbifold, each of those points
can carry a representation of its stabilizer. Under the McKay
equivalence, a sheaf at such a point can become a complex supported on
an exceptional curve. This changes both the pair condition and the
order in which the curve counts are summed.

Let $f:Y\to X$ be the crepant resolution of the coarse space of the
orbifold $\X$. A Bryan--Steinberg (BS) pair on $Y$ allows the
cokernel of its section to have support on contracted curves,
provided the derived pushforward of the cokernel is a sheaf of
dimension zero or the zero sheaf. The target admits no nonzero map
from any sheaf satisfying this pushforward condition. We compare the series counting these pairs on $Y$ with the
PT series of $\X$. On the orbifold we expand in increasing point
degree. On the resolution the same point charges also contribute to
exceptional curve degree, which takes precedence in the expansion.

Each coefficient is a virtual equivariant Euler characteristic.
Deformations and obstructions moving under the torus contribute their
characters, so in general the coefficient is a rational function of
torus weights. These weights belong to the coefficients. The charges
of the sheaves index the monomials of the series.

\emph{Informally,} assume the fixed loci of orbifold PT pairs are
proper for every numerical charge whose curve class comes from curves
and points on $Y$ under McKay. We call such curve classes multi-regular.
Then the orbifold PT series is rational in every curve class. In a multi-regular class that
rational function gives the PT counts when expanded by point degree
and the BS counts when exceptional curve degree is given greater
weight. If the coarse fixed locus
is also proper, the same expansions give the two reduced DT series.

For a first coefficient, consider the sign involution on the resolved
conifold. In the slice of Proposition~\ref{prop:conifold-slice}, the
even and odd parts of the target both have rank two over the base
line, and the odd Euler characteristic is four. Let $x$ record the
even Euler characteristic and let $s$ be the product of the two fibre
weights. The PT expansion starts with $(s+1+s^{-1})x^4$ at $x=0$.
The BS expansion starts with $(s+1+s^{-1})x^2$ at $x=\infty$ and
continues in decreasing powers. The first index already records three
torus weights.

\subsection{Geometric hypotheses and pair spaces}\label{sec:mckay-data}
Let $\X$ be a smooth separated connected complex Deligne--Mumford stack
of dimension three and finite type, with trivial generic stabilizer.
Its coarse map is $\pi:\X\to X$. Assume that $X$ is quasi-projective,
that $\X$ has a nowhere vanishing volume form, and that the hard
Lefschetz condition of \cite[\S2.4]{BCR} holds. The distinguished crepant resolution $f$ is
projective, has fibres of dimension at most one and is an isomorphism
over the free locus. An algebraic torus $T$ acts compatibly on
$\X,X,Y$. Assume an equivariant McKay equivalence
\[
 \Phi:D^b\Coh(Y)\xrightarrow{\sim}D^b\Coh(\X),
 \qquad \Psi=\Phi^{-1},
\]
with linearized McKay kernel. Both kernels are proper over both
factors, and the equivalence is $X$-linear. The
equivalence identifies the structure sheaves and satisfies
$Rf_*=\pi_*\Phi$. Under $\Psi$ the orbifold sheaves form the
perversity-zero McKay heart $\Per^0(Y/X)$
\cite[Thm.~1.4]{Cal}. This is an abelian category of complexes on $Y$
with ordinary cohomology in degrees $-1,0$.

All targets have proper support. A PT pair on $\X$ is a map
$\O_\X\to F$ with pure one-dimensional target and zero-dimensional
cokernel \cite[Lem.~1.3]{PTpairs}. For the BS condition put
\[
 \mathcal T_f=\{Q\in\Coh_{\le1,c}(Y):
               f_*Q\text{ has finite support and } R^1f_*Q=0\}.
\]
The subscript $c$ denotes proper support. A BS pair is a map
$\O_Y\to F$ with $F\in\Coh_{\le1,c}(Y)$, cokernel in $\mathcal T_f$,
and $\Hom(Q,F)=0$ for every $Q\in\mathcal T_f$
\cite[Def.~9.1]{BCR}, following Bryan and Steinberg \cite[Def.~14]{BS}. Point
sheaves lie in $\mathcal T_f$, so the last condition excludes point
subsheaves of $F$. Both theories include the pair with target zero.

\subsection{Full charges and the primary index}
Let $N=N_{\le1,c}(\X)$ be the group of numerical classes of compactly
supported sheaves of dimension at most one. Numerical equivalence
means equality of Euler pairings against every perfect complex.
Let $\Lambda=N_{0,c}(\X)\subset N$ be generated by point sheaves
with all stabilizer representations. The curve class is the image
$\beta$ of a full charge in $N/\Lambda$. It is \emph{multi-regular}
when it has a lift in $\Phi N_{\le1,c}(Y)$. The inverse transform
of a point sheaf is supported on a fibre of $f$, of dimension at most
one. Thus if one lift comes from $N_{\le1,c}(Y)$, every lift does.
Choose an origin $b_\beta\in N$ above $\beta$. A target of full charge
$a$ contributes its index times $q^{a-b_\beta}$. This defines
$\PT^{K,T}(\X)_\beta$ and, using $\Phi$ to measure the target charge
on $Y$, $\BS^{K,T}(Y/X)_\beta$. All signs are included in the index.

Write $\kappa$ for the character of the canonical line and
$s=\kappa^{-1}$. Indeed, the ratio of the pullbacks of the volume
under the action and under projection is a unit on $T\times\X$.
A unit in a Laurent polynomial ring over a domain is a monomial
times a unit of the domain. Evaluation at $1\in T$ makes that last
unit one. We use the coefficient field
$K_T=\operatorname{Frac}(\Q[\tfrac12 X^*(T)])$ to admit square
roots of characters.

Let $P$ be a pair space in one full charge and $i:P^T\to P$ its fixed
scheme. Its primary index is the localized Euler characteristic of
the symmetrized virtual structure sheaf, with no insertions
\cite[\S6]{NO}. For the fixed-determinant obstruction theory the
localization formula is
\[
 \chi\!\left(P^T,
   \frac{\O^{\vir}_{P^T}\otimes i^*K_{\vir}^{1/2}}
        {\lambda_{-1}((T_P^{\vir}|_{P^T})_{\rm mov}^{\vee})}\right).
\]
Here $K_{\vir}=\det(T_P^{\vir})^\vee$ and $\lambda_{-1}$ is the
alternating sum of exterior powers. The denominator records the moving
part of the virtual tangent complex. Properness of $P^T$ gives the
pushforward to a point. Section~\ref{sec:wall-frames} treats the
square roots for wall crossing, and Section~\ref{sec:numerical}
treats the volume-preserving endpoints.

\subsection{The two expansions}
Choose a self-dual generating bundle $V$ on a projective orbifold
compactification of $\X$ and a very ample line $A$ on its coarse
space. We use their restrictions. The fibres of a generating bundle
detect every stabilizer representation. With respect to $A$, the
Hilbert polynomial of $\pi_*(V^\vee\otimes F)$ is $d(F)k+e(F)$.
The constant term $e$ is positive on every nonzero effective point
class. For the second order choose a very general ample real divisor
class $\omega$ on a smooth projective compactification of $Y$ and put
\[
 L_\gamma(c)=e(c)+\gamma^{-1}\omega\cdot\operatorname{ch}_2(\Psi c),
 \qquad c\in\Lambda,\quad \gamma>0 .
\]
For small $\gamma$ the second term gives greater weight to the
exceptional curve degree of $\Psi c$.

The completion for a real linear functional $L$ on $\Lambda$ consists
of series with only finitely many exponents below each $L$-bound. We write
$P=\operatorname{Exp}_L(g/h)$ if $P$ belongs to this completion and
$hP=g$, where $g,h\in K_T[\Lambda]$ and $h\ne0$
\cite[Def.~2.17]{BCR}. This characterizes the expansion uniquely
when it exists. Indeed, the terms of lowest $L$-degree in a nonzero
series form a nonzero Laurent polynomial. The product of two such
polynomials is nonzero since $K_T[\Lambda]$ is a domain.

\newpage
\begin{theorem}\label{thm:main}
Under the hypotheses of Section~\ref{sec:mckay-data}, fix a charge origin in each curve class. Suppose the orbifold
PT fixed schemes are proper in every full charge with multi-regular
curve class.
\begin{enumerate}
\item For every curve class $\beta$, there
is a unique $F_\beta\in\operatorname{Frac}(K_T[\Lambda])$ such that
\[
  \operatorname{Exp}_{e}F_\beta=\PT^{K,T}(\X)_\beta .
\]
\item If $\beta$ is multi-regular, the same function satisfies
\[
  \operatorname{Exp}_{L_\epsilon}F_\beta=\BS^{K,T}(Y/X)_\beta
       \qquad(0<\epsilon\ll1).
\]
Use the same charge origin on both sides under McKay. Here $\epsilon$
is below the positive primary walls for the given curve multiplicity.
For a volume-preserving action the common function belongs to
$\operatorname{Frac}(\Q[\Lambda])$.
\item If $\beta$ is multi-regular and $X^T$ is also proper, the
two expansions above are the $\beta$-components, respectively, of
\[
 \frac{\DT^{K,T}(\X)}{\DT^{K,T}_0(\X)}
 \qquad\text{and}\qquad
 \frac{\DT^{K,T}(Y)}{\DT^{K,T}_{\rm exc}(Y)} .
\]
Here DT counts ideal sheaves of subschemes of dimension at most one.
The orbifold denominator counts zero-dimensional subschemes. The
resolution denominator includes all effective charges of zero
pushforward curve degree. Each quotient is taken in its own chamber.
\end{enumerate}
\end{theorem}

\subsection{From the stability path to the series}
Beentjes, Calabrese and Rennemo (BCR) place the two pair conditions at
opposite ends of a path of stability conditions
\cite[Prop.~9.3, Lemmas~9.7--9.10]{BCR}. They use Behrend-weighted
Euler characteristics to prove the numerical DT/PT identity, PT
rationality and the crepant resolution theorem
\cite[Thms.~6.12, 7.15, 9.11]{BCR}. We use their stability path.
For virtual indices we also need the endpoint identification on
families with their obstruction morphisms. Section~\ref{sec:support}
constructs this identification by normalizing the relative McKay
transform by its determinant.

At a wall a pair may split off a semistable sheaf. Kuhn, Liu and
Thimm (KLT) express the change of equivariant index across such a
wall in terms of the two factors
\cite[Thms.~5.2.7, 5.2.9, Prop.~6.1.2]{KLT}.\footnote{For BCR we follow the numbering in arXiv:1810.06581v2. For KLT we follow the numbering in arXiv:2512.23012v1.} Their earlier vertex
theorem concerns fixed asymptotic partitions
\cite[Thm.~1.3.1]{KLTv}. The general wall theorem requires compatible
obstruction morphisms under direct sum, including at a split pair
with repeated sheaf factors. It also requires proper fixed loci for
subtori acting on auxiliary spaces of framed objects. For the first
condition we compare a complex on a compactification with its
restriction to the boundary (Section~\ref{sec:wall-obstruction}).
For the second, endpoint properness first confines the invariant
curves to a projective subset of the interior. We then extend the
underlying wall object and its framing over a valuation ring
(Sections~\ref{sec:proper-support} and~\ref{sec:mixed-proper}).
This gives the finite wall identity of
Theorem~\ref{thm:finite-curve-wall} when $\kappa\ne1$.
For $\kappa=1$ the localized semistable coefficients need not admit
specialization. Section~\ref{sec:numerical} identifies the endpoint
indices with weighted Euler characteristics and proves their wall
identities by numerical Hall integration.

Finally, tensoring a wall sheaf by $A$ increases its secondary slope
by one. In the ordinary PT chamber, summing over these twists gives
a finite list of denominator factors. At the next wall the expansion
order reverses along one lattice direction. A recurrence in that
direction shows that the original denominator still clears the new
series (Section~\ref{sec:glue}). The punctual and contracted walls
determine the two DT divisors by evaluation on the vacuum
(Section~\ref{sec:dt-normalizations}).

\section{The stability path between the pair spaces}\label{sec:support}

Both pair conditions can be expressed by vanishing of maps to and from
sheaves in a single abelian category. BCR vary the slope cutoff that
selects these sheaves. For the equivariant index we need to know which
full charges can occur at each cutoff, and we need limits of the sheaves
that occur on a wall. We work on a projective compactification to take
limits. Section~\ref{sec:proper-support} will determine when their
supports stay in the original threefold.

\subsection{An ambient projective orbifold}
A projective orbifold here means a proper tame stack with projective coarse space and a generating bundle. The boundary of the compactification will also let us keep track of the scalar endomorphisms of the shifted structure sheaf in Section~\ref{sec:wall-obstruction}.

\begin{lemma}\label{lem:envelope}
A smooth separated complex orbifold $U$ with trivial generic inertia and quasi-projective coarse space admits an equivariant smooth projective orbifold compactification $W$ with divisorial boundary. One can choose a linearized self-dual generator on $W$. Every equivariant perfect $K$-class on $U$ extends in $K$-class to $W$.
\end{lemma}
\begin{proof}
We first compactify a quotient presentation of $U$. Put
$G=\mathrm{GL}_{\dim U}$ and let $F$ be the tangent frame bundle.
A finite stabilizer acts faithfully on tangent coordinates: by formal
linearization its kernel would act trivially on a whole formal
neighbourhood, contrary to trivial generic stabilizer. Thus $F$ has
trivial inertia. It is affine over $X$, as one sees on a finite quotient
chart by taking the finite quotient of its affine frame bundle. We have
$U=[F/G]$ and the invariant algebra on $X$ is $\O_X$.

Embed $X$ equivariantly in a projective $B$ using a linearized very ample line $A$; a power is linearizable by \cite[Thm.~2.14]{BrionLin}. Take $B$ to be the projective closure of $X$. The affine algebra of $F$ is generated by a coherent subsheaf, generated after twisting by $A^m$ by a finite-dimensional $G\times T$-space $H$ of sections. Take the closure of $F$ in $\mathbb P_B(\O\oplus A^m\otimes H^\vee)$. The relative GIT quotient of the semistable locus is projective over
$B$ because it is the relative Proj of the invariant homogeneous algebra. Over $X$, dehomogenizing in the invariant trivial coordinate recovers $F$ and its quotient $X$. This is a saturated open and all its points are properly stable, since the geometric fibres over $X$ are single orbits with finite stabilizers.

Canonical stabilizer reduction \cite[Thm.~2.11, Prop.~8.5]{EdidinRydh} gives a tame stack, unchanged over this open, with projective coarse space. The construction commutes with the flat strong base changes defining the torus action. Resolve functorially, blow up the boundary ideal, then resolve again, all away from $U$. The resolution on smooth charts descends and is equivariant by functoriality for regular morphisms \cite[Thm.~1.2.1]{TemkinResol}. The coarse modifications are projective: on finite quotient charts a product of translates of a homogeneous section nonzero on an orbit is invariant and nonzero there, so the coarse space of each relative Proj is the relative Proj of the invariant algebra.

On the smooth final stack the tangent representation is again faithful. If $m$ bounds the orders of stabilizers, tensor powers in degrees $0$ through $m$ contain all irreducible constituents of each stabilizer: products of matrix coefficients of a faithful representation generate the function algebra of the finite group, and their increasing spans stabilize only at that algebra. Add the dual of this sum to obtain $V$. The fibrewise criterion of \cite[Def.~2.2, Prop.~2.7]{Nironi} gives generating evaluation. Using $V$, a coarse ample twist and a finite invariant span of sections, any equivariant coherent sheaf $F'$ on $U$ is a quotient of a bundle restricted from $W$. The image in $j_*F'$ extends it coherently. Successive such presentations on the smooth $W$ give a finite equivariant bundle resolution. Apply this to the coherent constituents of a perfect class.
\end{proof}

We will use discreteness of the charge group. The compact-support numerical group on $Y$ embeds by extension by zero in that of a smooth projective envelope: all interior tests extend in $K$-class by coherent localization and regularity. Riemann--Roch and integral Euler pairings embed the latter group in a finite power of $\Z$ (choose a basis of the rational span of the tests). McKay gives the same finiteness on $\X$. Our arguments use full charges and coarse twists, so require no integral splitting of $N\to N/\Lambda$.

\subsection{Chamber pairs and their sheaf factors}
The cone $E$ of a pair $\O\to F$ has class $[F]-[\O]$. Thus
$\O_W[1]$, the cone for the zero target, has rank $-1$. We call it
the vacuum. To place a pair and its possible sheaf factors in one
heart, write $\Coh_{\ge2}(W)$ for the sheaves with no nonzero
subsheaf of dimension at most one. In the tilted heart
$\langle\Coh_{\ge2}(W)[1],\Coh_{\le1}(W)\rangle$, let $\mathcal A$
be the extension closure of the vacuum and the sheaves of dimension at
most one with proper interior support. The ordinary cohomology
sequence makes the interior sheaves a Serre subcategory of the tilt.
They are the heart of the full triangulated subcategory of complexes
with such cohomology. The vacuum has endomorphism ring $\C$, and
codimension gives Hom-vanishing in both directions between it and
these sheaves. Toda's criterion now gives an abelian category
$\mathcal A$ \cite[Prop.~3.6]{TodaDTPT}.

This category is noetherian. In a chain of successive quotients the
absolute rank and curve multiplicity are nonnegative integers and
eventually stabilize. Subsequent kernels are punctual. The ordinary
$H^0$ quotients stabilize by coherence. The increasing $H^{-1}$
then lie in one coherent reflexive hull and stabilize as well.
In rank $-1$ a geometric fibre belongs to $\mathcal A$ precisely
when $H^{-1}$ is torsion-free of trivial determinant, $H^0$ has
dimension at most one, and the complex is a shifted line near the
boundary. Indeed $H^{-1}$ is then an ideal $I_Z$; both
$I_Z[1]=\operatorname{cone}(\O\to\O_Z)$ and $H^0$ are generated by
the stated objects. This is the argument of \cite[Prop.~3.16]{BCR}
with interior support. In a family we impose the determinant
condition by taking the fibre in the ordinary Picard space. A line
pulled back from the base still occurs until scalar rigidification.

A coarse twist changes the point charge and preserves the curve
class. More precisely, for a lift $a$ of a curve class $B$, put
$u(B)=(A-1)a\in\Lambda$, with $A$ acting by tensor product. A general
coarse hyperplane represents this difference, and $A$ is trivial on
any finite point support. Thus $u(B)$ is independent of the lift,
$A^na=a+nu(B)$ and $e(u(B))=d(B)$. For positive multiplicity define
\[
 \nu(F)=e(F)/d(F),\qquad
 w(B)=-\omega\cdot\operatorname{ch}_2(\Psi u(B))/d(B),\qquad
 \zeta(F)=(w([F]_1),\nu(F)).
\]
Twisting adds one to the ordinary slope $\nu$. The primary slope
$w$ measures the exceptional curve degree of the same twist. We write $w(F)=w([F]_1)$ and use
either the cutoff $h$ for $\nu$ or the cutoff $(\gamma,h)$ for
$\zeta$, ordered lexicographically. A nonzero punctual sheaf has
infinite slope.

Away from equality, the upper class consists of sheaves all of whose
nonzero quotients lie above the cutoff. The lower class consists of
sheaves all of whose nonzero subobjects lie below it. A chamber pair
admits no nonzero map from the upper class and none to the lower class.
At equality either class can be enlarged to include the semistables
at the cutoff. This gives the two adjacent chambers. The weak wall
imposes only the strict upper and lower tests and admits equality on
either side of the pair. In the torsion triple of
\cite[Prop.~3.15]{BCR}, the outer terms are the maximal upper sheaf
subobject, which exists by noetherianity, and the maximal lower sheaf
quotient of $H^0$. They stay in the interior. For the subobject this
uses $\Hom(F,\O[1])=0$ locally away from the defect for
$\dim F\le1$. In particular the two orderings of the equal-slope
factors in \cite[Lem.~6.5]{BCR} make sense here at the level of
objects.

The primary slope can be irrational. To obtain open moduli spaces
and semistable limits, we realize the lexicographic sheaf test in a
fixed full charge by an ordinary modified Hilbert polynomial.

\begin{lemma}\label{lem:stability}
In each full charge the rank $-1$ pair loci in a chamber and on a weak wall are open and bounded. The rank-zero semistable stacks at a finite ordinary or lexicographic wall are open and bounded in each charge and have semistable reduction on the projective envelope. For $d\le D$ there are finitely many effective curve classes. The ordinary semistable sheaves with $0<d\le D$ have finitely many full charges modulo coarse twist.
\end{lemma}
\begin{proof}
Twist an ordinary semistable sheaf of positive multiplicity until
$0\le e<d$. If $d\le D$, only finitely many modified Hilbert
polynomials remain. Nironi's boundedness theorem applies to each
\cite[Thm.~4.27]{Nironi}. Every interior Euler test extends to the
envelope, so full charge is constant on each connected piece of
these bounded families. The ordinary Harder--Narasimhan (HN)
filtration of any sheaf with $d\le D$ has at most $D$ factors of
positive multiplicity. This gives finitely many possible curve classes.

It also gives the HN filtration for $\zeta$. Remove the punctual
torsion first. Primary slopes of the remaining subobjects belong to
a finite set. At each primary slope their secondary slopes are
discrete and bounded above by the maximal ordinary HN slope. Among
subobjects of maximal lexicographic slope choose one of largest
multiplicity. Saturation by punctual torsion could only increase
the secondary slope, so its quotient is pure. Induct on multiplicity.

\smallskip\noindent\emph{Realizing the lexicographic order.} On a finite list of curve classes the order and all ties of the primary slopes can be realized by a rational ample class, by rational linear algebra. After a common positive rescaling the primary numerator is $\lambda(u)=\chi(P\otimes u)$ for an integral vector-bundle class $P$ on $W$: on $Y$ take the difference $[\O(\Omega)]-[\O]$ and dualize its transform, by Riemann--Roch. The divisor line on the normal $Y$ is linearizable after a power \cite[Thm.~2.14]{BrionLin}. Extend the Euler test by Lemma~\ref{lem:envelope}. For the comparison on the envelope use $\chi(P\otimes u)$ on every ambient charge; the restriction to interior subquotients agrees with the original test.

Use $w$ also for the rational slope with the same order on these
classes. We claim that one value of $t$ makes $\nu+tw$ and $(w,\nu)$
give the same semistability test, including ties, for every sheaf of
the fixed full charge. The issue is uniformity in the sheaf.

Let $F$ be $(\nu+tw)$-semistable and write $v=e(F)/d(F)$.
Give its ordinary HN factors the data $(d_i,w_i,\nu_i)$, in decreasing
order of $\nu_i$. The quantity $B_0=\sum_i d_iw_i(\nu_i-v)$ belongs
to a finite set. Indeed, normalize the full charges of the factors
modulo twist. The only remaining contribution is $\lambda$ applied
to the sum of their twist shifts, and this sum is fixed by the total
charge and the normalized word. Let
$S_j=\sum_{i\le j}d_i(\nu_i-v+t(w_i-w(F)))$. Each prefix of the HN
filtration is a subobject of $F$, so $S_j\le0$ and $S_r=0$ for the
last index $r$. Summation by parts gives
\[
 \sum_i d_i(\nu_i-v)^2+tB_0
    =\sum_{j<r} S_j(\nu_j-\nu_{j+1})\le0 .
\]
Suppose a subsheaf $H$ ties with $F$ for the combined slope but has
$w(H)\ne w(F)$. Both $H$ and $F/H$ are semistable for the combined
slope. Apply the estimate to their direct sum, which has the same full
charge as $F$. Its ordinary HN slopes include those of $H$. Their
weighted average thus satisfies
\[
        t|w(H)-w(F)|=|\nu(H)-v|\le C\sqrt t
\]
with $C$ depending only on the full charge. The nonzero primary gaps
have a positive lower bound. Hence such a tie is impossible for all
large $t$, uniformly in $F$. For any individual sheaf, it suffices
to test the largest subslope for each of finitely many curve classes.
Its semistability can therefore change only at a tie of the kind just
excluded. Its eventual test is lexicographic, proving the claim.

\smallskip\noindent\emph{A projective sheaf moduli problem.} Write $P=\sum b_j[E_j]$, choose surjections $(V^\vee)^{m_j}\to E_j A^{k_j}$ with kernels $K_j$, and put $M=1+\sum m_j$. For integer $t$, the dual generating bundle
\[
 V^\vee\oplus\bigoplus_j(K_j\oplus E_j A^{k_j+Mtb_j})
\]
has leading coefficient $Md$ and constant term $M(e+t\lambda(u))$.
Thus its ordinary slope is $\nu+tw$. Indeed replacing $E_jA^{k_j}$ by its additional coarse twist changes only the constant term, by $Mtb_j\chi(E_j\otimes u)$. For this generator the semistable sheaf stack has a universally closed good moduli morphism to the projective GIT quotient \cite[\S6, Thm.~6.22(2)]{Nironi}. Extend the moduli point over the trait by projectivity. GIT semistable replacement for the quotient presentation extends the prescribed generic sheaf after finite extension of the fraction field \cite[Thm.~11.1, Rem.~11.2]{GITreplacement}. For an invariant sheaf supported in a projective interior subset one may work on a thickening containing its scheme support. A power of its ideal kills any flat model since it kills the generic fibre. Thus reduction preserves interior support in this case.

\smallskip\noindent\emph{The torsion conditions in families.}
Let $F$ be a flat family of sheaves over a finite-type base $S$. We
may replace $S$ by its reduction. The geometric generic HN filtration
on each irreducible component descends to its function field by
uniqueness. Spread out the filtration, shrinking so that its short
exact sequences have flat factors of constant full charge. On a
further dense open these factors are $\zeta$-semistable: for each
positive-dimensional factor this is the fixed-charge semistability
open proved above, and a punctual factor has slope $+\infty$.
Noetherian induction yields a finite stratification on which these
are the fibrewise $\zeta$-HN filtrations. In particular their full
factor charges, taken across \emph{all} strata, form a finite list.

When rationalizing the primary test on the possible curve classes,
replace $\gamma$ by the corresponding rational primary value if it
is attained, or by any rational number in the corresponding gap
otherwise. Call this cutoff $\gamma'$, and the rational slope $w'$.
Choose a single integer $t$ above the semistability threshold for
each factor charge and large enough that $tw'+\nu$ orders all the
listed slopes and $t\gamma'+h$ as the lexicographic order does.
This also preserves ties. Each fibre filtration is now semistable
factor by factor for this one generating bundle and is strictly
decreasing in its slope. By uniqueness it is the ordinary HN
filtration for this bundle. The minimum factor tests all quotients
and the maximum factor tests all subobjects. Consequently each
lexicographic torsion condition on $S$ is a single ordinary
extremal-slope condition on $S$. These conditions are open by
\cite[Thm.~2.6, Prop.~7.1(1)]{BCR}, whose proof uses projective Quot
and the boundedness of possible destabilizing quotients
\cite[Lem.~4.13, Prop.~4.15]{Nironi}. Either strict convention at an
attained finite endpoint is covered, since the possible ordinary
slopes at bounded multiplicity are discrete.

For the pair condition choose the two indicated open torsion pairs
$(\mathcal T,\mathcal F)$, $(\widetilde{\mathcal T},\widetilde{\mathcal F})$
on opposite sides when treating the weak wall. Nonzero punctual sheaves
have infinite slope and lie in $\mathcal T$.
By \cite[Lemmas~4.1, 4.4--4.5, Prop.~4.6]{BCR},
$\Hom(E,\widetilde{\mathcal F})=0$ is equivalent to
$H^0(E)\in\widetilde{\mathcal T}$, and
$\Hom(\mathcal T,E)=0$ is equivalent to the conjunction of $H^1(\mathbb D E)=0$ and
$H^0(\mathbb D E)\in
\langle\Coh_0,\mathbb D\mathcal F\rangle_{\rm ex}$, where
$\mathbb D=R\mathcal Hom(-,\O)[2]$. These are open on the
rank-minus-one determinant fibre by the proof of their proposition:
the latter extension closure is an open quotient-closed class by
duality and tilting, and codimension duality for curves and points
holds on the smooth envelope. The additional use of $H^1(\O)=0$
in their Lemma~4.2 serves only to make fixed determinant open in
the ambient stack. Here the base of these tests is the determinant
fibre itself. Properness of the boundary makes avoidance by the
non-line locus open. Boundedness follows from the next lemma.
\end{proof}

\subsection{Finiteness along the path}
At fixed ordinary cutoff both the possible pair charges and the sheaf charges at equality are finite for bounded multiplicity. Along a primary wall the secondary cutoff traverses infinitely many integers. Here one needs finiteness transverse to a single lattice direction.

\begin{lemma}\label{lem:windows}
Fix a bound $D$ on $d$. At an ordinary finite cutoff the pair charges form a finite set. At $(\gamma,h)$ the pair charges are finite below every $L_\gamma$-bound. Wall sheaf charges at primary slope $\gamma$, for all secondary slopes together, satisfy this last finiteness modulo $\ker L_\gamma$. At an active primary wall this kernel on $\Lambda$ is cyclic and the coarse twist of every active sheaf is a positive multiple of its oriented generator. For each full pair charge the secondary tails are the adjacent primary chambers.
\end{lemma}
\begin{proof}
\emph{Ordinary bounds.} As in \cite[Lem.~7.2]{BCR}, the structure sheaves $\O_Z$ of curve multiplicity at most $D$ have finitely many charges below any $e$-bound. At a fixed polynomial this follows from projectivity of Quot
\cite[Thm.~2.7]{BCR}, applied on the projective envelope. For the lower bound on $e$, adding $m$ disjoint free points to such a quotient gives a family of dimension at least $3m$ (there are only finitely many ways to remove them). Arbitrarily negative $e$ would therefore give unbounded dimensions in a fixed finite list of Quot schemes, by grouping $e$ modulo the modified degree of an ordinary point. At rank $-1$ write $H^{-1}E=I_Z$, $H^0E=H$. In the ordinary $h$-chamber the nonpunctual HN factors of $H$ have slope at least $h$.

The charge of the pair target is $[\O_Z]+[H]$. The lower bound on
$e(\O_Z)$ therefore turns an upper bound on the target degree into
one on $e(H)$. All positive-dimensional factors have slope at least
$h$ and their total multiplicity is at most $D$. This bounds each
slope above and also bounds the punctual length. The same lower
bound on $e(H)$ bounds $e(\O_Z)$ above. Thus only finitely many full
pair charges occur below each $e$-bound. In a given charge the two
cohomology sheaves range in bounded families, as do their extensions.

For the other bound apply $\mathbb D$. It fixes the vacuum, sends a pure curve sheaf to its codimension-two dual and a point sheaf to its dual shifted by $[-1]$. Self-duality of $V$ and Serre duality on compact supports change $e$ to $-e$ and preserve $d$. The torsion tests at an irrational $h$ correspond to the tests at $-h$ by \cite[Lem.~7.4]{BCR}. At a rational cutoff the slopes of bounded multiplicity lie in
$(1/D!)\Z$. Choose an irrational cutoff in the adjacent gap on the
desired side. The torsion tests are the same there. A weak-wall pair is an extension of an adjacent pair and an equal-slope sheaf by the torsion triple. At bounded $d$ their ordinary full charges range in finite sets, so their extensions are bounded.

\smallskip\noindent\emph{Bounds along a primary wall.} We compare the ordinary and mixed torsion pairs before taking any virtual index. For $G$ in the ordinary upper class at $h$ and strict mixed lower class at $(\gamma,h)$, normalize the decreasing ordinary HN slopes $s_i$ by subtracting $n_i=\lfloor s_i-h\rfloor$. The normalized charges range in a finite set. Their difference from the charge of $G$, with the sign chosen as actual minus normalized, is
\[
 \sum_{j=1}^r(n_j-n_{j+1})u(B_1+\cdots+B_j),\qquad n_{r+1}=0.
\]
Every prefix is a subobject of $G$ of ordinary slope at least $h$. If its primary slope were $\gamma$ or higher, it would violate the strict mixed lower test. The primary slope of each prefix is consequently smaller than $\gamma$, and all generators have positive $L_\gamma$ since $L_\gamma(u(B))=d(B)(1-w(B)/\gamma)$. For the ordinary lower and mixed upper classes, normalize the slopes upward into $[h-1,h)$, using negative suffix shifts. Each suffix quotient has primary slope strictly greater than $\gamma$ and again the generators have positive $L_\gamma$. Unequal secondary thresholds add only factors in the bounded intervening ordinary interval: truncate the high-slope prefix or low-slope suffix first. For the limiting primary test the same generators have nonnegative degree and yield finiteness modulo the kernel.

To pass from these sheaf bounds to a mixed pair, take its filtration
by the ordinary torsion triple \cite[Prop.~3.15, proof of
Prop.~8.16]{BCR}. The middle factor is an ordinary pair. The upper
sheaf subobject lies in the mixed lower class by the pair test, and
the lower sheaf quotient lies in the mixed upper class for the same
reason. These two outer factors are precisely the intersections bounded
above. For a mixed semistable sheaf use its two ordinary HN pieces,
moving the mixed cutoff slightly to allow equality. The bounds just obtained are preserved by finite sums. At fixed charge all factors have finitely many possible full charges. In a one-sided ordinary slope interval fixing a full charge bounds the other end for the HN factors, so all extension stacks at that charge are bounded.

For sheaves of one primary slope twist until the minimum ordinary slope is nonnegative and apply the limiting intersection bound just proved. Coarse twist changes no primary slope and its shift lies in the kernel. Write $\Lambda_\Q=\Lambda\otimes\Q$. On this space the pair $(e,\operatorname{ch}_2\Psi)$ is injective: by Riemann--Roch on $Y$, a class of dimension at most one annihilated by all divisor tests is a rational multiple of a point, on which $e\ne0$. A very general $\omega$ separates the countably many rational numerical curve classes. For $c\in\ker L_\gamma$ with $e(c)=0$ the very general choice forces $\operatorname{ch}_2(\Psi c)=0$, hence $c=0$. Thus $e$ embeds this integral kernel into $\Z$. At an active wall the nonzero twist $u(B)$ lies in the kernel, so the kernel is infinite cyclic. Orient its generator by $e>0$.

\smallskip\noindent\emph{Stabilization of the secondary tails.} Only the finitely many positive $w(B)$ for $d(B)\le D$ can be primary walls. For the secondary tails, let $-b$ be a uniform lower bound for $L_\gamma$ on the active sheaves. Compare the torsion triples for $h$ and $0$. Apply the torsion triple toward cutoff zero to a pair at $h$.
It gives a residual pair at zero and a wall sheaf with primary slope
$\gamma$ whose secondary slopes lie between $0$ and $h$. This is the
decomposition used in \cite[Prop.~3.15, Lem.~8.25]{BCR}. There are at most $D$ factors. For $L_\gamma$ bounded above by $x$, the residual has $L_\gamma\le x+Db$, hence its $e$ ranges over a finite set. The removed terms have $e\ge0$ when $h>0$ and $e\le0$ when $h<0$. Thus the pair $e$ has a uniform lower bound for $h>0$ and upper bound for $h<0$. For a fixed total charge $v$, a change at $h$ requires a nonzero
slope-$h$ sheaf and a residual pair of degree at most $L_\gamma(v)+b$.
The sheaf contributes $hd$ to $e(v)$, with $d\ge1$. For $h>0$
the residual has a uniform lower bound on its $e$; for $h<0$ it has a
uniform upper bound. The equality of the two contributions with $e(v)$
is therefore impossible once $|h|$ is large.

For each individual pair the remaining primary comparison is its secondary limit: ordinary subsheaf slopes are bounded above by the maximal ordinary upper-slope subobject (punctual subobjects violate every test), and quotient slopes are bounded below by the corresponding lower-slope quotient of $H^0E$. Only finitely many primary slopes enter. This proves the chargewise tail assertion. In these arguments a choice of origin changes a bound by one of finitely many constants, because the curve labels are finite.
\end{proof}

\subsection{Identifying the endpoint, including its obstruction theory}
BCR identify the two endpoint pair conditions in their projective
setting \cite[Prop.~9.3]{BCR}. Here the targets have proper support
in an open threefold, and equality of virtual indices requires a
comparison of obstruction morphisms. We first identify the pair at a
geometric point, then normalize the relative McKay transform so that
it compares the derived fixed-determinant spaces.

\begin{proposition}\label{prop:ends}
Above all positive primary walls the chamber is PT. Below them, on multi-regular charges, McKay identifies the chamber and the BS moduli space, with its usual primary virtual index.
\end{proposition}
\begin{proof}
At the large-primary endpoint the only upper sheaves of the
multiplicities under consideration are punctual. The lower test forces $H^0(E)$ to be punctual, and the
upper test excludes punctual subobjects. These are the PT tests in
the pair heart \cite[Lemmas~3.11, 8.20]{BCR}. At the other endpoint
the upper class tests every nonpunctual quotient $G$ by the inequality
$\omega\cdot\operatorname{ch}_2(\Psi u([G]_1))<0$
\cite[Def.~9.4, Lem.~9.6]{BCR}. To use BCR's description of this
class under McKay, consider the perverse decomposition
\[
  H^{-1}(\Psi G)[1]\hookrightarrow \Psi G
                  \twoheadrightarrow H^0(\Psi G).
\]
The two ordinary sheaves have dimension at most two since $f$ has
fibres of dimension at most one. Every surface over the coarse support
dominates a curve, so its general coarse hyperplane section has
positive $\omega$-degree. A sheaf of dimension at most one whose
shift is perverse has zero ordinary pushforward. Testing at the generic
point of its image shows that all its curve components are contracted.
An ordinary perverse sheaf over finite coarse support lies in
$\mathcal T_f$. These support and sign tests give
\cite[Lemmas~9.7--9.8]{BCR} on our proper supports.

Write $J=\Psi E$, $I=H^{-1}J$, and $Q=H^0J$. Since $J$ is an
extension of one $\O_Y[1]$ and inverse transforms of curve sheaves,
these are its only cohomology sheaves. Put
$\mathcal C_f=\{C\in\Coh(Y):Rf_*C=0\}$. The perversity is important
here. For an ordinary sheaf $T$, the conditions for $T[1]$ to be
perverse are $f_*T=0$ and $\Hom(\mathcal C_f,T)=0$
\cite[\S2.4.1]{BCR}. The second vanishing holds for $I$. It holds for
$H^{-1}$ of every perverse factor and for $\O_Y$, since objects of
$\mathcal C_f$ are supported on the exceptional locus. In a triangle
of successive extensions the new $H^{-1}$ is an extension of the old
one by a subsheaf of $H^{-1}$ of the next factor. Now $f_*I=
\pi_*H^{-1}E\subset\O_X$. Thus the torsion subsheaf $T\subset I$ has
$f_*T=0$ and satisfies both perversity conditions. The sheaf
$\Phi(T[1])$ is supported on the coarse defect of $E$, and is in the
limiting upper class by \cite[Lem.~9.8]{BCR}. If $T\ne0$, truncation
gives a nonzero map $T[1]\to J$, contradicting the upper test.

The same filtration shows $R^1 f_*Q=0$: this condition on ordinary
sheaves is preserved by quotients and extensions because $f$ has
relative dimension at most one. Thus $Q$ is an ordinary perverse
sheaf, so $\Phi Q$ is a sheaf over the coarse defect. Any nonzero
quotient of $\Phi Q$ in the limiting lower class would transform back
to a nonzero map from $Q$ to an ordinary sheaf by
\cite[Lem.~9.8, (9.6)]{BCR}. Ordinary truncation identifies maps to
that sheaf from $Q$ and from $J$. The lower test excludes the
quotient, so $\Phi Q$ is upper and the proof of
\cite[Lem.~9.8, (9.7)]{BCR} gives $Q\in\mathcal T_f$.

The vacuum frames $I^{\vee\vee}$ off the preimage of the proper
coarse defect. Its divisor $D$ is exceptional, since the defect has
dimension at most one. The compactly supported class
$a=[J]-[\O_Y[1]]$ is numerically a class of dimension at most one by
multi-regularity. For every complete contracted integral curve
$\Gamma$, Riemann--Roch gives
$0=\chi(\O_\Gamma,a)=-D\cdot\Gamma$: the leading term of $a$ is
$-D$ since $Q$ has dimension at most one. Each exceptional divisor
dominates a curve by the fibre bound. Slice by a general coarse
hyperplane meeting these curves. Its inverse image is smooth by
Bertini and the contracted curves on the slice have negative definite
intersection matrix, as in \cite[Lem.~2.13]{BCR}. The slice of $D$
is orthogonal to each of these curves and hence zero. Thus $D=0$
and $I=I_C$ with its vacuum framing.

We have $H^1(Y,Q)=0$ from the definition of $\mathcal T_f$. Codimension
and compact-support Serre duality give $\Ext^{1,2}(Q,\O_Y)=0$. Hence
$I_C\hookrightarrow\O_Y$ extends uniquely to $J\to\O_Y[1]$, whose
fibre is a sheaf $F$ in an exact sequence
$0\to\O_C\to F\to Q\to0$ (equivalently, $J$ is the cone of
$\O_Y\to F$). For $T\in\mathcal T_f$, codimension identifies
$\Hom(T,F)$ with $\Hom(T,J)$, which vanishes by the upper test.
This gives a BS pair. Conversely, for a BS pair the image $\O_C$
of the section has $R^1f_*\O_C=0$, by $R^1f_*\O_Y=0$ and
$R^2f_*I_C=0$. Its target is consequently an ordinary perverse
sheaf over a curve. Its transform is a curve sheaf. For upper $G$,
$H^0(\Psi G)\in\mathcal T_f$ and
$\Hom(G,\Phi J)=\Hom(H^0(\Psi G),F)=0$. For lower $G$,
$\Psi G$ is an ordinary sheaf in $\mathcal T_f^\perp$, so
$\Hom(\Phi J,G)=\Hom(Q,\Psi G)=0$
\cite[Lemmas~9.7--9.10]{BCR}.

\smallskip\noindent\emph{The determinant and the boundary in families.}
On either compactification take the homotopy fibre, over the trivial
line, of derived determinant on perfect complexes. In rank $-1$ the
determinant framing also fixes the scalar automorphism. Determinant
is defined on derived tests \cite[\S3.1]{STV}.
For any derived base $S$, apply the Fourier--Mukai kernel to the
interior family, obtaining $J_S$. The convolution identities with
the inverse kernel pull back from $\C$ to $S$, so relative transform
commutes with further change of base. Use the normalization
\[
                  J_S^{\rm n}=J_S\otimes\det(J_S).
\]
It has a functorial trivialization of its determinant:
$\det(K\otimes L)=\det K\otimes L^{\operatorname{rk} K}$
for invertible $L$. Locally this identity follows on finite cell
presentations from the determinant of a free module and additivity
in triangles, and is compatible with restriction. In particular on
a shifted line $L[1]$ the normalization is the evaluation
$L\otimes L^\vee[1]\simeq\O[1]$.

Let $B\subset X\times t_0S$ be the coarse image of the source
family's non-line locus, working locally on $S$. This closed support
is proper over $t_0S$, as its closure in the proper envelope misses
the boundary. Outside $B$ the determinant-framed source is the
vacuum. $X$-linearity and preservation of $\O$ put $J_S$ on its
shifted-line locus there. Glue $J_S^{\rm n}$ to the vacuum on the
complement of $f^{-1}B$ in $\overline Y\times S$, using the
evaluation just described on the overlap. The underlying topological
spaces of derived schemes are those of their classical truncations.
One may enlarge $B$ while staying proper in the interior: the two
gluings agree by the same evaluation on the common refinement.
In particular the construction commutes with arbitrary derived base
change. It gives a morphism of the derived determinant fibres and
on geometric points agrees with the preceding comparison.

\smallskip\noindent\emph{Recovering the arrow.}
On a local Artin base consider a determinant-framed complex $K$
whose special fibre is a BS complex. Off the non-line locus $D$ of
that fibre the determinant frame gives a projection
$K\to\O[1]$. To extend it uniquely it suffices to kill degrees
zero and one in $R\Gamma_D R\mathcal Hom(K,\O[1])$. On the closed
fibre, apply this functor to $I_C[1]\to K_0\to Q$. For $I_C[1]$
the result lies in degrees at least two since
$R\underline{\Gamma}_D\O\in D^{\ge2}$ and $I_C$ is a sheaf. For $Q$ the
assertion is the vanishing of $\Ext^{1,2}(Q,\O)$ above, since
$Q$ is supported on $D$. In a small extension, perfection of $K$
identifies the kernel term with this closed-fibre complex tensored
with the square-zero ideal, giving the vanishing by induction.
The fibre of the extended projection is a flat sheaf by the
fibrewise Tor-amplitude criterion. The boundary map $\O\to F$ in its triangle recovers the section,
uniquely and compatibly with reduction. The arrow-to-complex map is therefore
formally \'etale; both sides are locally of finite presentation. An
automorphism of a determinant-framed complex preserves the unique
projection. Thus the map is representable and universally injective
and it is onto on geometric points. It is an isomorphism onto this
classical locus.

\smallskip\noindent\emph{Comparison of obstruction morphisms.}
On a geometric fibre the tangent of the normalized transform is
\[
             v\longmapsto \Psi(v)
                       +\mathrm{id}_{J}\,\operatorname{tr}_{J}(\Psi(v)).
\]
Indeed the tangent of determinant is the trace
\cite[Prop.~3.2]{STV}, given on a stack chart by the same supertrace
on a finite locally free presentation. The plus sign makes this the
projection modulo scalars since $\operatorname{tr}_{J}(\mathrm{id})=-1$.
For each object the trace-free tangent identifies with the cone of
scalar inclusion, shifted by one. On the envelope this cone vanishes
off the proper defect and hence can be computed on the interior.
On each coarse open the Fourier--Mukai equivalence identifies the
endomorphism complexes and respects multiplication by coarse
functions. The sources of scalar inclusion after pushforward agree
since $Rf_*\O_Y=\pi_*\O_\X=\O_X$. The displayed tangent is therefore
an isomorphism on the two cones. Both derived endpoint opens have
perfect cotangent complexes, by properness, smoothness of their
envelopes and the determinant fibre construction. Their relative
cotangent is zero by the fibre criterion, so the comparison is
\'etale and its classical bijection is an isomorphism. Functoriality
of the map from the derived cotangent restricted to truncation to the
classical cotangent now identifies the obstruction morphisms, hence
the virtual structure sheaves. Transporting a determinant root gives
the same primary index; independence of the root with rational
coefficients is proved in Proposition~\ref{prop:wall-root}.
\end{proof}

\section{A properness criterion at the PT endpoint}
\label{sec:proper-support}
A family of sheaves with proper interior support can acquire support
on the boundary at its special fibre. The canonical section of the
reduced inverse image of an invariant coarse curve gives a PT pair.
We use these pairs to confine all invariant curves of bounded degree
to one projective subset of the interior. Use the compactification and polarization of Section~\ref{sec:support}, with coarse space $\bar X$. Say the invariant curves of degree at most $D$ are \emph{bounded in the interior} if one projective closed subset $P_D\subset X$ contains every $T$-invariant complete integral curve of $A$-degree at most $D$.

\begin{theorem}\label{thm:core}
The following conditions are equivalent.
\begin{enumerate}
\item The PT fixed schemes are proper for every full charge whose curve class is multi-regular.
\item The invariant curves of degree at most $D$ are bounded in the interior for every $D$.
\item The PT fixed schemes are proper for every full charge.
\end{enumerate}
For fixed $D$, it suffices in (1) to test the finitely many charges of $\mathcal O_{(\pi^{-1}C)_{\rm red}}$ obtained from invariant complete integral curves $C$ of degree at most $D$ meeting the free locus. A subset $P_D$ obtained this way gives properness for every full charge with $d(F)\le D$.
\end{theorem}
\begin{proof}
\emph{Which full charges detect curves?} Complete integral curves of positive degree $d\le D$ belong to finitely many projective Hilbert schemes of $\bar X$. Indeed $0\le p_a(C)\le (d-1)(d-2)/2$. For the upper bound the difference of consecutive Hilbert functions of $C$ dominates the Hilbert function of a general hyperplane section. Its $d$ distinct points impose at least $\min(n+1,d)$ independent conditions in degree $n$, by interpolation in a linear coordinate separating them on an affine chart. Summing up to large $n$ gives the bound. Avoiding the boundary is open in the Hilbert family.

To bound the charges detected by these curves we need flat families
of the reductions $\mathcal C=(\pi^{-1}C)_{\rm red}$. Pull back the universal curve on each reduced integral parameter stratum and reduce the resulting total space. Its generic fibre is geometrically reduced in characteristic zero. Generic flatness and openness of geometric reducedness give a dense open on which the reduced total space has flat, geometrically reduced fibres. Their supports agree with those of the original inverse image since the reduction has nilpotent ideal. This argument can be checked on a smooth atlas. Noetherian induction now gives finitely many flat families.

Each family has proper relative support, so every perfect Euler test
is locally constant. This gives finitely many full charges. For each
of them we have a PT pair: the stack $\mathcal C$ is a reduced integral
curve since the coarse map is a homeomorphism on underlying spaces. On an \'etale chart the reduced curve is equidimensional and its ring injects into the product of its localizations at the minimal primes. Thus $\mathcal O_{\mathcal C}$ is pure and its canonical quotient
section has zero cokernel.

The nonfree locus in $X$ has dimension at most one. Indeed a finite stabilizer in codimension one acts trivially along the divisor, and determinant one then forces a trivial tangent action. In characteristic zero the finite action is formally linearizable, and a kernel would contradict trivial generic inertia. If $C$ meets the free locus, it therefore meets the nonfree locus in finitely many points. The support of its inverse McKay transform lies on the proper transform over the free locus together with fibres of dimension at most one over these points. Its curve class is multi-regular.

\smallskip\noindent\emph{From pairs to a projective support set.} Suppose (1) holds for the indicated finite list. The images in $\bar X$ of the universal target supports over their proper PT fixed schemes are proper and lie in $X$. Their union contains each invariant $C$ meeting the free locus, since the canonical section is fixed. Adjoin the complete curve components of the closed nonfree locus. Their number is finite and they account for all remaining curves. This gives $P_D$, including after algebraically closed field extension by the finite-type Hilbert parameter spaces.

\smallskip\noindent\emph{From support to properness.} Conversely, purity excludes isolated components in the support of a PT target. The generator evaluation surjects onto $F$, so $\pi_*(V^\vee\otimes F)$ has its entire coarse support. Every irreducible component has $A$-degree at most $d(F)$ and an invariant target has invariant components because $T$ is connected. Its support consequently lies in $P_{d(F)}$. Extend a fixed generic pair over a trait in the projective moduli of stable pairs on the compactification \cite[Thm.~1.1, Lemmas~2.24 and 2.26, arXiv version]{Lin}. A power of the ideal of $P_{d(F)}$ kills the generic target and hence the whole target by flatness over the trait. The special pair is interior, fixed by separatedness, and has the original full charge by local constancy. The interior fixed scheme in this charge is thus open and closed in the compactified fixed scheme of its Hilbert polynomial and is projective. The vacuum is a point. This proves (2)$\Rightarrow$(3). Condition (3) implies (1).
\end{proof}

The set $P_D$ bounds pure curve supports for the torus under consideration. A sheaf with an isolated point away from every complete invariant curve need not be supported on $P_D$. For example, take the identity resolution of $\mathbb A^3$ with
weights $(1,1,0)$ for $\mathbb G_m$. There are no complete curves,
so the only nonempty PT space is the vacuum. But
$\operatorname{Hilb}^1(\mathbb A^3)^T$ is the affine fixed axis.
The punctual DT wall consequently needs a separate support bound.

\section{A symmetric obstruction morphism before rigidification}
\label{sec:wall-obstruction}
Suppose a semistable pair splits as a pair and a sheaf. Its
endomorphisms include maps between the summands in both directions.
The wall formula uses these mixed terms. More precisely, KLT require
a bilinear perfect complex on pairs of objects, with duality exchanging
the inputs, and an obstruction morphism on the diagonal compatible
with direct sum \cite[\S1.2.2, (3)--(4), Assumption~5.2.4(c)]{KLT}.
We construct both on the compactification $W$. The vacuum there has
scalar cohomology from $W$ itself, while the desired threefold
duality uses the volume only on the interior. A boundary condition
on endomorphisms corrects the scalar part. The derived stack of
objects with identified boundary restrictions will supply the map to
the cotangent complex.

Let $U\subset W$ be an invariant open of a smooth connected proper tame
complex threefold stack with projective coarse space. Fix an equivariant
volume form $\kappa\O_U\simeq K_U$. A pair complex on $W$ is a
shifted line away from a closed set proper in $U$, its defect. In
rank zero let $\mathfrak N$ be an open of the stack of flat sheaves of
dimension at most one supported in $U$. In rank $-1$ use an open of the
classical fixed-determinant stack of universally gluable complexes on $W$
which are shifted lines off a proper interior defect. Here ``fixed''
means the unit point of the Picard \emph{space}; the determinant line
from the base and its scalar automorphisms are retained. The argument
applies to any direct sum for which the two source stacks and their
sum stack have these descriptions. We call such a sum permissible.
Write $q$ for the map that divides the stabilizer of every nonzero
object by its central scalars.

\subsection{The boundary condition}
Choose an invariant effective divisor $D$ outside $U$ clearing the poles
of the volume and put $s=\kappa^{-1}$. The volume gives a section
$\eta$ of $M=sK_W(D)$ with zero divisor $E$. Put $C=D+E$ and suppose
$C\ne\varnothing$. Define
\[
 P=R\Gamma\O_W(-D),\qquad A=R\Gamma M,\qquad Q=R\Gamma(M|_C).
\]
Since $M(-C)=\O_W(-D)$, restriction to $C$ gives a triangle
$P\xrightarrow{u}A\to Q$. We will choose a subspace of boundary values in $Q$. Its intersection
with the values coming from $A$ must be the line spanned by the
volume, so that only the scalar and its Serre dual survive. The
following vanishing makes that choice possible.

\begin{theorem}\label{thm:wall-obstruction}
If $u=0$ in the derived category of torus representations, the above
stacks carry the bilinear complexes and symmetrically compatible
obstruction morphisms of \cite[Assumption 5.2.4(c)]{KLT}, for all
permissible sums. On the rigidified rank $-1$ stack the theory is the
usual trace-free fixed-determinant theory. The vanishing holds for
$\kappa\ne1$. It also holds if $D\ne0$ and
$H^1(\O_W)\to H^1(\O_D)$ is injective.
\end{theorem}
\begin{proof}
\emph{Vanishing and the residue pairing.}
Multiplication by the section of $C$ factors both through $R\Gamma\O_W$
and through $sR\Gamma K_W$. The first has trivial weights: for a smooth
projective variety this follows from the connected action on singular
cohomology and Hodge decomposition. For a tame orbifold pass to its
coarse space and then to an equivariant projective resolution, using
exact coarse pushforward and rationality of quotient singularities.
Serre duality gives the weights in the second factor. If $s\ne1$ the
two weight sets are disjoint. In the second case $H^0(P)=H^3(A)=0$
and $H^1(u)=0$ by the first factorization. Its Serre transpose is
$H^2(u)$. Equivariant vector spaces for a torus are semisimple, proving the asserted
vanishings.

The boundary pairing will be used over every test base, so we choose
its linear data over the ground field. Adjunction gives $M^2|_C=s\omega_C$. The product and trace on $C$
pair $Q$ perfectly into $s\mathbb C[-2]$. Since $u=0$, $A$ embeds in
$Q$ on cohomology. The pairing on its image vanishes: the product
lifts to $M^2$ on $W$ and the adjunction trace factors through the
connecting map to $R\Gamma(sK_W)[1]$. The induced map
$Q/A\to sA^\vee[-2]$ is an isomorphism, since it is the connecting
map to $P[1]$ followed by Serre duality. Choose an equivariant
isotropic complement $A'$: in any graded splitting subtract half its
induced form using the perfect cross-pairing with $A$. Set
\[
 K=\mathbb C\eta\subset H^0(A),\qquad
 L=K\oplus\operatorname{Ann}_{A'}(K)\subset Q.
\]
Then $Q/L=sL^\vee[-2]$. These graded linear operations may be realized
once on complexes: split the differentials of equivariant vector spaces
and choose a homotopy from the composite $K\to L\to Q$ to restriction
of $\eta$. The zero restriction of the form to $L$ has a nullhomotopy,
which may be averaged with its graded transpose. Pull back these fixed
choices from the point throughout.

\smallskip\noindent\emph{The bilinear complex.}
Work on the product of two moduli stacks and write $p$ for the
projection which forgets $W$. For the universal objects put
$H_{ij}=R\mathcal Hom(E_i,E_j)$. A sheaf has zero boundary value;
set $V_i=0$ in that case. In rank $-1$ let $V_i$ be the dual of the
base line whose pullback is $\det E_i$.
On $C$ one has a specified isomorphism $E_i|_C=V_i[1]\otimes\O_C$:
the determinant recovers the dual of a shifted line. This base line is unique since $p_*\O_W=\O$ universally. In a
sheaf family its acyclic trivialization off the support extends uniquely
to the whole determinant. Indeed on a noetherian test scheme the flat
projection has regular fibres of depth at least two along the support.
The flat local depth inequality gives depth at least two in the total
space there. Extension across this subset applies to the trivialization
and its inverse, and uniqueness ensures compatibility with pullback.
This also proves compatibility of the boundary identifications with
sums. Write $V_{ij}=V_i^\vee\otimes V_j$ and set
\[
 B_{ij}=\operatorname{fib}\big(Rp_*(H_{ij}M)\oplus V_{ij}L
                       \longrightarrow V_{ij}Q\big),
\]
where the arrow is the difference of restriction and inclusion. In
other words, an endomorphism term on $W$ is allowed precisely with a
choice of boundary value in $L$ and an identification of the two
restrictions. If one input is a sheaf, $V_{ij}=0$ and multiplication
by the volume identifies the complex with ordinary relative Hom on
its proper support. Proper
perfect pushforward and Cartier restriction give perfect complexes
commuting with base change (for duality on $W$ and its Cartier divisor see
\cite[Theorem~2.22, Corollary~2.30]{NironiDual}).
Direct sums distribute in each variable and scalar weights are $(-1,1)$.

To see why this restriction restores threefold duality, write $P_{ij}=Rp_*H_{ij}(-D)$ and
$A_{ij}=Rp_*(H_{ij}M)=sP_{ji}^\vee[-3]$. The restriction
$A_{ji}\to V_{ji}Q$ is transpose to the boundary
$V_{ij}Q\to P_{ij}[1]$. This is relative duality for the Cartier
sequence: multiply the sequence by the reversed Hom complex, compose,
and take supertrace. The boundary trace is the connecting map for
$M^2(-C)=sK_W$ followed by the trace of $W$. On $V_i[1]$ this
uses minus the ordinary trace on $V_i$. Thus the two maps
\[
 V_{ij}L\longrightarrow P_{ij}[1],\qquad
 A_{ji}\longrightarrow V_{ji}(Q/L)
\]
are transposes. More explicitly, the fibre definition gives triangles
\[
 P_{ij}\longrightarrow B_{ij}\longrightarrow V_{ij}L
       \longrightarrow P_{ij}[1],\qquad
 B_{ji}\longrightarrow A_{ji}\longrightarrow V_{ji}(Q/L).
\]
Dualize the second and tensor with $s[-3]$. The identifications
$A_{ji}^\vee=s^{-1}P_{ij}[3]$ and $(Q/L)^\vee=s^{-1}L[2]$
give the first triangle, including its connecting map by the transpose
calculation. We obtain $B_{ij}\simeq sB_{ji}^\vee[-3]$. Composition in the
divisor sequences and the chosen nullhomotopy on $L$ define this map.
Both commute with base change, direct sum and tensoring by base lines.

On a sheaf diagonal this is ordinary Serre duality. On a rank
$-1$ diagonal split $H_{ii}$ by $-\operatorname{tr}$ into scalars and
trace-free endomorphisms. The splitting is orthogonal and trace-free
endomorphisms are supported in $U$. Their pairing is the usual graded
Serre pairing via $\eta$. The scalar complex is
$A\times_Q^R L=K\oplus sK^\vee[-3]$: the intersection in $Q$ is $K$
and the quotient by $A+L$ is $sK^\vee[-2]$. Residue evaluation and its graded transpose give the hyperbolic
form on these two terms. This is the scalar part of the same
comparison used for mixed blocks, so its normalization agrees at
direct sums. Together the two summands give the required symmetric
isomorphism on the diagonal.

\smallskip\noindent\emph{The morphism to the cotangent complex.}
The subspace $L$ in the definition of $B_{ij}$ specifies a condition
on Hom complexes. To obtain a morphism to the cotangent complex we
also keep track of a boundary identification on the objects themselves.
Consider
\[
 \mathfrak G=\operatorname{Perf}(W)\times^R_{\operatorname{Perf}(C)}
                      \operatorname{Perf}(\mathbb C).
\]
A family consists of a perfect complex on $W$, a complex from the
base, and an identification of their restrictions to $C$. On the
open of shifted rank-$r$ bundles the boundary target is
$\operatorname{Map}(C,B\mathrm{GL}_r)$. The divisor $C$ is proper
and tame over $\C$, hence formally proper and flat over the field,
and $B\mathrm{GL}_r$ has affine diagonal
\cite[Example~4.3.3(i), Thm.~5.1.1]{HLPmap}. On $W$, smoothness and
properness in characteristic zero give a saturated category
\cite[Thm.~6.6]{BLS}. Exterior product identifies its families with
perfect complexes on the product \cite[Prop.~4.6]{BFN}, so its derived
moduli stack is the stack of objects of \cite[Cor.~3.15]{TVdg}.

The boundary identifications give a map $g:\mathfrak N\to\mathfrak G$
from the classical stack. Define
\[
 G_{ij}=Rp_*H_{ij}\times^R_{V_{ij}R\Gamma\O_C}V_{ij}.
\]
Taking tangents commutes with the fibre product. A deformation on
$W$ and a deformation of the base line must therefore agree on $C$,
which gives the pullback tangent $G_{ii}[1]$.
Multiplication by $\eta$ on $W$ and $C$, and $1\mapsto\eta$ in $L$,
define $G_{ij}\to B_{ij}$. The specified homotopy on $K$ identifies
the restrictions on the last factor. The obstruction morphism is
\[
 B_{ii}^\vee[-1]\longrightarrow G_{ii}^\vee[-1]=g^*\mathbb L_{\mathfrak G}
                         \longrightarrow \mathbb L_{\mathfrak N}.
\]
For a sheaf this is the truncation morphism since all boundary terms
vanish.

In rank $-1$ we check the obstruction property separately on the
trace-free and scalar parts. Tensoring with the base determinant separates
$B\mathbb G_m$ and the determinant-trivialized classical stack.
The same tensor action separates the derived glued Picard factor:
tensoring by a glued line changes determinant by its inverse. After
fixing determinant, the derived gluing adds no boundary deformation.
Indeed a perfect complex restricting to a shifted line at the points
of $C$ is a shifted line there also on derived tests, by Tor amplitude,
and determinant recovers both this line and its identification. Thus
on the trace-free summand the displayed morphism is the truncation
morphism for the derived fixed-determinant stack. On the Picard factor
the classical map is induced by the base line, whose tangent
generator maps to $\eta\in K$. The scalar cotangent map is therefore
the projection $\O[-1]\oplus\kappa\O[2]\to\mathbb L_{B\mathbb G_m}
=\O[-1]$. The two terms pair under the symmetry. Removing them gives
the trace-free theory and its symmetric compatibility under the
rank $-1$ gerbe in the sense of \cite[Def.~2.5.4]{KLT}.

\smallskip\noindent\emph{The split object over a base.}
Write $m$ for a permissible direct sum and put
$D_B(i,j)=B_{ij}^{\vee}[-1]$ and $D_G(i,j)=G_{ij}^{\vee}[-1]$. On the product of the two classical
moduli stacks the square of \cite[\S1.2.2, (4)]{KLT} factors as
\[
\begin{array}{ccccc}
 \displaystyle\bigoplus_{i,j=1}^2D_B(i,j)
 &\longrightarrow&\displaystyle\bigoplus_{i,j=1}^2D_G(i,j)
 &\longrightarrow&m^*\mathbb L_{\mathfrak N}\\
 \big\downarrow&&\big\downarrow&&\big\downarrow\\
 D_B(1,1)\oplus D_B(2,2)
 &\longrightarrow&D_G(1,1)\oplus D_G(2,2)
 &\longrightarrow&\mathbb L_{\mathfrak N_1\times\mathfrak N_2}.
\end{array}
\]
The first two vertical arrows project onto the diagonal
blocks. To see the first square, dualize the maps of homotopy
pullbacks. Multiplication by $\eta$, restriction to $C$, and the
chosen homotopy on $K$ all commute with block inclusion. For the
second square, the acyclic trivialization of the sheaf determinant
identifies $g\circ m$ with direct sum of the two glued objects.
This identification gives a homotopy between the two composites of
stacks. Taking cotangents gives the second square, since the tangent
of derived direct sum includes the diagonal blocks. This
is a diagram of maps on the product stack. Pulling it back to any
test scheme $S$, including a nonreduced one, preserves this homotopy.
The right column is the derived pullback of the cotangent arrow on the
stacks. Its target maps naturally to $\mathbb L_S$.

For example take $E=I\oplus(F\otimes V)$ with $V$ a vector bundle
on $S$. Put $H(A,B)=Rp_*R\mathcal Hom(A,B)$. The mixed complexes
before shifted duality are $H(I,F)\otimes V$ and
$H(F,I)\otimes V^\vee$. The sheaf diagonal is
$H(F,F)\otimes\mathcal End(V)$. The differential of tensor product
on families sends $(u,v)$ to $u\otimes1+1_F\otimes v$, by the
Leibniz rule on square-zero extensions. Thus the sheaf block sees
deformations of the multiplicity bundle, including its infinitesimal
automorphisms. For instance, over the dual numbers the automorphism
$1+\varepsilon v$ of $V$ acts by $1+\varepsilon(1_F\otimes v)$ on
the sheaf summand. The mixed blocks have zero supertrace. On a
decomposable endomorphism $a\otimes b$ the sheaf diagonal contributes
$\operatorname{str}_F(a)\operatorname{tr}_V(b)$. In the rank $-1$
total the scalar projection is $x\mapsto -\operatorname{str}_E(x)1_E$,
where $1_E=(1_I,1_F\otimes1_V)$. Rigidification removes this joint
scalar and its dual, while the sheaf alone is rigidified by its own
identity $1_F\otimes1_V$. KLT impose direct-sum compatibility on
the unrigidified obstruction theories. Assumption~5.2.4(c) also
requires a symmetric descent under each individual scalar gerbe.

\smallskip\noindent\emph{Rigidifying a sheaf.}
For a nonzero rank-zero charge the endomorphism complex has scalar
weight zero. There can still be nonscalar stabilizers. To descend the
obstruction theory along $q$, KLT require the vanishing of the map
in \cite[Lemma~2.5.5(ii), (57)]{KLT}. Consider its composite with
the cotangent map of the gerbe,
\[
 \kappa\O[2]\longrightarrow q^*\mathbb L_{\mathfrak N^{\rm pl}}
             \longrightarrow\mathbb L_{\mathfrak N}.
\]
It is the symmetric dual of scalar inclusion followed by the
obstruction morphism. We compute that composite via determinant. Take the derived determinant relative to $D$, canonically
trivialized there since $F|_D=0$. Its differential is
\[
 Rp_*R\mathcal Hom(F,F(-D))\xrightarrow{\operatorname{tr}}
                 R\Gamma\O_W(-D)\otimes\O_{\mathfrak N}.
\]
At a geometric point on a scheme this is
\cite[Prop.~3.2]{STV}. We need the identity over the classical base
of the universal sheaf, including its nilpotents. On the product with that
base, the differential of the determinant on $\mathbf{Perf}$ is a
functional on the perfect endomorphism complex. Trace duality
identifies it with a degree-zero endomorphism $a_F$ of $F$. Since $F$
is a sheaf, this is an ordinary sheaf map. For a bundle $P$ the formula
$\det(1+\epsilon v)=1+\epsilon\operatorname{tr}(v)$ gives
$a_P=1$. On $P\oplus F$, additivity of determinant fixes the two
diagonal blocks, and invariance under independent scalar
automorphisms kills the mixed blocks. Conjugation by the unipotent
automorphism with lower-left entry $p:P\to F$ then gives
$a_Fp=pa_P$. Locally choose $p$ surjective to conclude $a_F=1$.
The identity descends because it is an equality of sheaf maps.
Consequently the functional is supertrace on the family.
For the corresponding identity of Atiyah classes under a global
bounded locally free presentation, see \cite[Cor.~5.10]{KuhnAt}. For the passage to the relative trace, let $j_D$ be the inclusion
of $D$ on the product with the base. The perfect complex
$R\mathcal Hom(F,F)$ restricts to zero there. By adjunction its
derived maps to $(j_D)_*\O_D$ vanish in every degree. The Cartier
triangle therefore lifts its trace uniquely to $\O(-D)$ before
pushforward. This lift computes the differential of the relative
determinant with its specified boundary trivialization. Serre duality identifies the covector on
$R\Gamma\O_W(-D)$ with the chosen section
$\eta\in H^0(sK_W(D))$. Evaluating the dual trace on this covector,
with the cotangent shift, is the map from $\kappa\O[2]$ obtained by
dualizing the scalar endomorphism of the universal sheaf. Its
composite to $\mathbb L_{\mathfrak N}$ thus factors through the
cotangent map of the relative determinant. The extended acyclic
trivialization identifies that classical determinant map, on families
and automorphisms, with the constant map. It supplies a nullhomotopy
of the composite on the stack. Since
$\mathbb L_q=\O[-1]$ and
$\operatorname{Hom}(\kappa\O[2],\mathbb L_q[-1])=0$, its lift in
(57) likewise vanishes. The cited lemma now gives the symmetrically
compatible obstruction morphism after rigidification, including at
objects with residual stabilizers.
\end{proof}

\section{Framing the heart and orienting the master spaces}
\label{sec:wall-frames}
At a wall several sheaf summands can have the same slope. To integrate
their strictly semistable extensions, Kuhn--Liu--Thimm attach vector
spaces and linear maps to each object, then impose stability on the
whole diagram. Their framing functor assigns to an object a vector
space of dimension determined by its charge. It must be exact on its
domain, detect endomorphisms, and give bundles of scalar weight one in
families \cite[Def.~2.4.1]{KLT}. For sheaves, sections after a large
twist have these properties on a bounded family. A pair also has a
shifted rank-one term whose sections lie in degree $-1$. We use jets
at a point outside the sheaf support to place both terms in degree
zero.

\subsection{A vector-bundle functor on the wall objects}
Let $W$ be the smooth integral tame compactification with coarse map
$\pi:W\to Z$, equivariant generating bundle $V$, and equivariant
embedding $i:Z\hookrightarrow P=\mathbb P^m$; write $A$ for the
pullback of $\O_P(1)$. Fix a torus-fixed coarse point $p$ of its
nonempty boundary (take a closed orbit of that projective boundary).
Consider the compactified heart of interior modifications. The objects
used below have $K=\mathcal H^{-1}(E)$ torsion-free,
$T_0=\mathcal H^0(E)$ of dimension at most one, and no other ordinary
cohomology. Near $p$ they are shifted bundles, with rank zero allowed.
\begin{proposition}\label{prop:wall-frames}
A single equivariant framing of \cite[Definition 2.4.1]{KLT} covers
any bounded collection of such objects. Any full finite-type charge
stack in this collection has a quotient presentation by a product of
general linear groups acting on a quasi-affine scheme. Stable auxiliary
quiver spaces over it and their closed mixed fixed spaces have the
equivariant resolution property after scalar rigidification, meaning
that every equivariant coherent sheaf is a quotient of an equivariant
vector bundle.
\end{proposition}
\begin{proof}
Fix two positive integers $k,N$ to be chosen uniformly below.
Write $J=\mathfrak m_p^N\O_W$, $G=\bigoplus_{a=0}^m\O_P(a)$,
$\Pi=i_*\pi_*(V^\vee\otimes-)$ and $\mathcal B=i_*\pi_*\mathcal
End(V)$. The functor $\Pi$ identifies quasi-coherent sheaves on $W$
with right $\mathcal B$-modules. On affine coarse charts $V$ is a
projective generator by exact coarse pushforward and the generating
bundle evaluation; its Hom functor commutes with direct sums. The
Morita equivalences glue, commute with affine change of base, and give
an equivalence also on derived categories. Choose $l>0$ making
$\mathcal B(l)$ globally generated. Put
\[
 M_E=\Pi(J\otimes^L E\otimes A^k),\qquad
 D_b(E)=R\operatorname{Hom}_P(G,M_E(-b)),\qquad b=0,l.
\]
The family versions are perfect and commute with base change, by
proper perfect pushforward on $W$. We work on the domain on which $E$ is a
shifted bundle near $p$ and both $D_b$ are in degree zero. These are
open Tor-amplitude conditions, closed under extensions and summands.
Both $D_b$ induce exact vector-bundle functors there, with scalar
weight one. Their dimensions are numerical, the sums over $a$ of
$\chi(J\otimes^L E\otimes V^\vee\otimes A^{k-a-b})$.

\smallskip\noindent\emph{Concentration in families.}
To cover the collection, stratify a bounded parameter family by
flatness and base change for $K,T_0$. Choose $k$ by uniform Serre
vanishing for both cohomology sheaves with the twists
$V^\vee A^{k-a-b}$. Choose $N$ so that sections of every resulting
twist of $K$ inject into their jets along $p$. Fibrewise this follows
by Krull intersection and torsion-freeness on the integral $W$. On
each stratum the sections and the jets are vector bundles by base
change: $K$ is locally free near $p$, whose fixed thickening has exact
tame pushforward. The noninjectivity loci for increasing $N$ are
descending closed subsets with empty intersection. Thus one $N$
suffices. The jet sequence now leaves only $H^1$ on each twisted $JK$.
This contributes in degree zero for $K[1]$. For $T_0$ the original
Serre vanishing still applies because $JT_0=T_0$ on its support. Tensor with $J$ has no higher
Tor on these sheaves since $K$ is free near $p$ and $J=\O$ away
from $p$. The ordinary truncation triangle gives the two desired
concentrations.

\smallskip\noindent\emph{Recovering morphisms.}
Recovering an object map from its map on $D_0$ requires two checks.
The jet modification must preserve maps, and a map between the
underlying complexes must respect the $\mathcal B$-action.
First, tensoring by $J$ is fully faithful on degree-zero morphisms
between these families. Indeed
away from $p$ it is the identity. The internal Hom near $p$ before
modification is a vector bundle in degree zero. Relative fibre depth
three gives vanishing of local cohomology in degrees zero and one
even over a nonreduced noetherian affine base, so morphisms extend
uniquely there. After modification the internal Hom has no negative
cohomology near $p$, and its degree-zero sheaf has no sections
supported at $p$: the modified target there is a sum of copies of the
ideal $J$ up to the common shift. Restriction on morphisms is thus
injective after modification, giving the assertion.

Write $M=M_E$ and $N'=M_{E'}$. For a coherent sheaf $H$ on $P$, or
$H=\mathcal B^{\otimes^L q}$, one has
\begin{equation}\label{eq:frame-negative}
 \operatorname{Ext}^{j}_P(H\otimes^L M,N')=0\quad (j<0).
\end{equation}
On each fibre the source lies in degrees at most zero, with
$\mathcal H^0$ of dimension at most one; the target lies in degrees
at least $-1$ and $\mathcal H^{-1}$ has no subsheaves of dimension at
most one. For the latter assertion $JK$ is torsion-free and coarse
pushforward preserves absence of such sections: annihilation by a
power of a coarse ideal implies annihilation by its extended power.
In negative degree the only possible contribution is an ordinary map
from the source's $\mathcal H^0$ to the target's $\mathcal H^{-1}$.
Its image would have dimension at most one, so it vanishes. Relative perfect pushforward commutes with base change, so
the vanishing extends to classical affine tests. The same proof allows
additional vector-bundle twists. 

The free bar resolution computes
$\mathcal B$-linear derived Hom by totalizing the groups of derived
maps from $\mathcal B^{\otimes^L q}\otimes^L M$ to $N'$. It resolves
$M$ by the unit contracting homotopy after forgetting the action.
By \eqref{eq:frame-negative}, degree zero of its totalization is
the equalizer of the first two cofaces. Thus a morphism between
underlying complexes is a module morphism precisely when it commutes
with the algebra action in the derived category, and the lift is
unique. Since $G$ is tilting by the resolution of the diagonal
\cite{Beilinson}, the underlying maps on $M$ are detected on the
degree-zero Beilinson modules $D_0$. With full faithfulness of the
jet modification this proves that $D_0$ is a framing.

\smallskip\noindent\emph{A quotient presentation in families.}
The framing detects maps. For a quotient presentation we must also
recognize from matrices when a change of basis comes from an
isomorphism of objects. This is the reason for retaining the second
twist $D_l$. In bases of
$D_0,D_l$ record the two Beilinson algebra actions and the
matrices $D_l\to D_0$ of multiplication by all generators
$s\in H^0(\O_P(l))$ and $u\in H^0(\mathcal B(l))$. This defines an
equivariant map of the simultaneous frame bundle to affine matrix
space. An isomorphism of matrices on any affine test gives underlying
isomorphisms $f_0:M\to N'$ and $f_l:M(-l)\to N'(-l)$ by relative
tilting. The $s$'s force $f_l=f_0(-l)$: the basepoint-free map
$\O(-l)\to H^0(\O(l))^\vee\otimes\O$ has bundle cokernel $Q$ and
$\operatorname{Hom}(M(-l),N'\otimes Q[-1])=0$. The $u$'s then
ensure $f_0$ is $\mathcal B$-linear. Indeed the kernel of the
evaluation onto $\mathcal B$ satisfies \eqref{eq:frame-negative}, so
the generators detect equality on $\mathcal B\otimes^L M$.

Morita and
the jet calculation recover the unique isomorphism of the original
families with bases. Thus the matrix map is a finite-type monomorphism,
including on nonreduced tests. The source is an algebraic space since
based automorphisms vanish, and separated quasi-finiteness over an
affine scheme makes it quasi-affine \cite[Tag 082K]{Stacks}.

Adding further frames and based quiver arrows gives affine morphisms,
and relations are closed; the stable open remains quasi-affine. Divide
by the changes of basis modulo their central diagonal scalar, which
acts trivially on this parameter scheme. Closed fixed spaces pull back
to closed quasi-affine subschemes. A coherent equivariant sheaf on any
of these parameter schemes is generated by finitely many sections,
whose finite-dimensional group spans supply an equivariant vector
bundle surjecting onto it. This works with the geometric and auxiliary
tori included and descends to the asserted quotients.
\end{proof}

\subsection{One square root on the entire master space}
A square root of the virtual canonical line defines the symmetrized
virtual structure sheaf. Later we localize first at a subtorus of the
product of the geometric and auxiliary tori. We therefore need a
root on that intermediate fixed space as well. A root on the entire
master space gives both restrictions with their required characters.

\begin{proposition}\label{prop:wall-root}
Let $\mathfrak U=[R/G]$ be a connected finite-type charge open, where
$R$ is a complex scheme of finite type and $G$ is a product of general
linear groups. Suppose $T$ acts and the perfect complex $B$ on
$\mathfrak U^2$ has the exchange duality of
Theorem~\ref{thm:wall-obstruction}. Then $\det\Delta^*B$ admits an
algebraic equivariant square root after the isogeny $[2]:T'\to T$.
After the scalar correction the result holds on the rigidification.
For a smooth framing with auxiliary torus $S$ acting trivially on the
base, the resulting root is defined on the whole framed space over
$T'\times S$.
\end{proposition}
\begin{proof}
Write $X$ for the homotopy quotient of $R(\mathbb C)$ by
$G(\mathbb C)$. Forget equivariance. The odd shift in the exchange
duality makes $\det B$ invariant under the interchange of factors.
We adapt the diagonal argument of \cite[Lemma 6.1]{NO} to
the quotient stack. The topological divisibility, its algebraic lift
and its equivariance require separate checks. The integral
cohomology of $X$ is of finite type, by the Serre spectral sequence for
$X\to BG$. The K\"unneth formula in degree two has no Tor terms since
$H^0$ and $H^1$ are free. Thus the outer components of
$c_1(\det B)$ are equal, including their torsion. The middle component
lies in $H^1(X)^{\otimes2}$ and is antisymmetric for the ordinary flip.
On the diagonal each $a\otimes b-b\otimes a$ gives $2a\smile b$.
It follows that $c_1(\det\Delta^*B)$ is even.

The algebraic Kummer obstruction to a root is this class modulo two.
Indeed complex finite-coefficient comparison on the terms of the
simplicial atlas gives the same comparison on its descent spectral
sequence, compatibly with Kummer; the same holds for the iterated torus
quotient. The equivariant obstruction therefore restricts to zero on
$X$. The Serre filtration for $X\to X_T\to BT$ identifies this kernel
in degree two with the image of $H^2(BT,\mathbb F_2)$, since
$E_2^{1,1}=0$ and $X$ is connected. The isogeny kills every class in
this image. Kummer exactness supplies the algebraic root. Its scalar
weight is zero because twice that weight is zero; hence it descends to
the rigidification. Removing the scalar and its dual changes the
virtual determinant by a power of $\kappa$, whose square root exists
on $T'$.

For a smooth framing map $h$, take the trivial $S$-linearization on
the root from the base. The relative virtual tangent has class
$T_h-\kappa^{-1}T_h^\vee$ \cite[(58)]{KLT}. Its virtual canonical
line has root $\kappa^{-\mathrm{rk}(T_h)/2}\det(T_h)^\vee$, with
integral $S$-characters. The product is the asserted root.
\end{proof}

In \cite[Lemma~2.6.2]{KLT} the polarization by weights constructs
a fixed-locus root when the middle weight $\kappa^{1/2}$ is absent.
That condition can fail for the action in the theorem or after
restriction to a subtorus. Proposition~\ref{prop:wall-root} supplies
an actual line on the entire master space. 

Over $\mathbb Q$ any two such roots give the same index. On the full
fixed locus their quotient is a line $J$ of order dividing two and
weight zero. The operator $J-1$ lowers the dimension
filtration of coherent $K$-theory by generic triviality, so $1+J$ is
invertible over $\mathbb Q$ and $J-1=0$ as an operator. This reasoning
also applies after exterior product with a test space by filtering by
dimension of the support in the fixed factor.

Thus the root above may
be used in the proof of \cite[Lemma 2.6.4]{KLT} for any nontrivial
$\kappa$, including a divisible character. For a mixed character $w$
restrict this same line to $M^{(\ker w)^\circ}$, and localize there in
stages. When the intermediate locus is proper, the only denominators
needed are Euler factors of weights nontrivial on $(\ker w)^\circ$.
The remaining denominators are therefore prime to every divisor
coming from a multiple of the primitive weight of $w$. This is the
pole cancellation used in the master-space residue. Pulling the geometric action back by the isogeny preserves
these properness tests: the image of the connected kernel upstairs is
the connected kernel downstairs of a positive multiple of $w$.

\section{Properness for the mixed torus}\label{sec:mixed-proper}
A master space carries the geometric torus $T$ and a second torus
$S=\mathbb G_m$ scaling the framing maps. The pole cancellation in
\cite[Lem.~2.6.4]{KLT} requires properness on each connected kernel
\[
 T_w=(\ker(w:T\times S\to\mathbb G_m))^\circ,
 \qquad w=\mu z^n,\quad n\ne0 ,
\]
where $z$ is the standard character of $S$. The projection
$T_w\to T$ is surjective: on the Lie algebras the $S$-coordinate
can cancel any value of $\mu$, since $n\ne0$. Thus a fixed diagram
has a $T$-invariant underlying object, even when its framing moves
under each torus separately.

Surjectivity controls the support of the underlying object. The
framing could still have a nonproper family of limits. For example,
let $T=S=\mathbb G_m$ act on $\mathbb A^1$ with character $tz^{-1}$.
The full torus fixes only the origin, whereas the diagonal kernel
projects onto $T$ and fixes the whole affine line.

There are two valuative questions. For properness we start with a
stable diagram over the fraction field. We may modify an integral
model on its special fibre to obtain a stable limit. For openness of
stability the integral family is already specified. We must extend a
generic destabilizing flag inside that very family. Proposition~\ref{prop:mixed-reduction}
treats the first question, and Lemma~\ref{lem:flag-openness} treats
the second.

\subsection{The wall category}
Work in the extension heart generated on the smooth projective tame envelope $W$ by $\mathcal O_W[1]$ and sheaves of dimension at most one with proper interior support. Write $r=-\operatorname{rk}$ and $d$ for the modified curve multiplicity. A \emph{model} over a DVR is a relatively perfect complex whose geometric fibres belong to the indicated locus. Semistable reduction permits a finite extension of the fraction field and a dominating DVR.

Fix a pair charge $v$ and an ordinary or lexicographic finite curve wall. On sheaves let $b$ be the numerator of the difference from the cutoff, with the lexicographic order for a mixed wall. Thus $b$ is additive and strictly positive on nonzero punctual sheaves. Extend $b$ by zero on the vacuum. Write $\mathcal D$ for the full category defined by
\[
 b_v(E)=0,\qquad b_v(E')\leq0\quad(E'\subset E),
 \qquad b_v(x)=b(x)-r(x)b(v).
\]
Call these objects central. An image between two central objects has
degree both nonnegative as a quotient and nonpositive as a subobject.
It therefore has degree zero. The subobject inequalities then put
the kernel, image and cokernel in $\mathcal D$. The additive integer
$r+d$ is positive on its nonzero objects: a nonzero object of rank
and multiplicity zero would be punctual and have positive degree.
Thus $\mathcal D$ is abelian of finite length. Its rank-zero objects
are semistable pure curve sheaves.

For a pair in $\mathcal D$ the lower cutoff forbids a nonzero
central sheaf subobject. The upper cutoff forbids a nonzero central
sheaf quotient. Such sheaves form a Serre subcategory of $\mathcal D$,
so in finite length there is a largest such subobject and a largest
such quotient. Removing the appropriate one gives the adjacent pair,
as in the torsion decomposition of \cite[Prop.~3.15, Lem.~6.5]{BCR}.

\begin{proposition}\label{prop:mixed-reduction}
Assume the heart, wall and adjacent chamber conditions above are open in families of perfect complexes with prescribed determinant, and that their loci and all factor types for the fixed charge are bounded. Suppose invariant central sheaves and invariant pairs of the charges in one adjacent torsion decomposition admit semistable reduction. Then every invariant weak-wall pair over the fraction field admits a weak-wall model. An invariant generic pair satisfying the other adjacent chamber condition admits a model in that chamber.

For a KLT framed auxiliary space or master assume an exact framing realized by a derived functor commuting with change of base on the bounded central objects and their subquotients. Suppose its stable-equals-semistable rigidification is an algebraic space of finite type and the secondary stability test for the total class is an additive rational subobject inequality, with finitely many numerical types. Let $H$ be an acting subtorus projecting onto $T$ such that the
forgetful map intertwines the $H$-action with the given geometric
$T$-action via that projection. Then its $H$-fixed locus is proper. This includes the mixed subtori of \cite[Lem.~2.6.4]{KLT}.
\end{proposition}
\begin{proof}
\emph{A model on the wall.}
A trait is the spectrum of a discrete valuation ring $R$, with generic
point $\eta$ and closed immersion $\iota:s\hookrightarrow\operatorname{Spec}R$.
We use the same $\iota$ for its base change to $W$.
Decompose the generic weak pair into a wall sheaf and a pair in the
known chamber. The decomposition is canonical, so the geometric
isomorphism classes of both factors are invariant. By hypothesis
the factors have models after a trait extension. We must still lift
the extension class between them. Relative Hom on $W$ is perfect;
hence a power of the uniformizer $t$ clears the denominator of this
class. Rescaling one generic factor by that power gives an isomorphic
middle term. Its model has central special fibre by extension closure.

The determinant condition persists in this construction. A sheaf
supported in relative codimension at least two has canonically
trivial determinant by the depth argument of
Theorem~\ref{thm:wall-obstruction}. During modifications supported on
the closed fibre the determinant can change only by a vertical divisor.
The special fibre of $W_R$ is geometrically integral, so such a
divisor is pulled back from the trait.

\smallskip\noindent\emph{Changing chamber on the special fibre.}
Start with a weak model $E_0$ of a generic pair satisfying the desired
chamber test. At step $i$ decompose the special fibre and make an
elementary modification,
\[
 0\longrightarrow B_i\longrightarrow (E_i)_s\longrightarrow Q_i
 \longrightarrow0,\qquad
 E_{i+1}=\operatorname{fib}(E_i\longrightarrow \iota_*Q_i).
\]
Restriction to the closed fibre gives
$0\to Q_i\to(E_{i+1})_s\to B_i\to0$ in the heart, while the generic
fibre stays fixed. If wall quotients are forbidden, $Q_i$ is the maximal wall quotient and $Q_i\to Q_{i+1}$ is surjective: its cokernel would be a wall quotient of $B_i$. If wall subobjects are forbidden, $B_i$ is the maximal wall subobject and $B_{i+1}\to B_i$ is injective: its kernel would be a wall subobject of $Q_i$. Nonisomorphisms strictly decrease the positive multiplicity of the wall term. An infinite sequence therefore stabilizes with a nonzero wall term.

\smallskip\noindent\emph{A persistent wall factor.}
The obstruction to termination would be a compatible forbidden
factor to every infinitesimal order. We show that it would give the
same forbidden factor on the generic fibre. In the quotient case restart where the comparisons are isomorphisms and put $H_j=\operatorname{cone}(E_j\to E_0)$. It is a sheaf with successive quotients $\iota_*Q_i$. The factorization of $t$ through $E_i\to E_{i+1}\to E_i$ induces these comparisons on adjacent graded pieces. Consequently the filtration is the $t$-adic filtration: multiplication by $t$ maps each graded quotient isomorphically to the next and is surjective between the corresponding tails by finite descending induction. Thus $H_j$ is flat over $R/(t^j)$ by the local flatness criterion, and $H_{j+1}/t^jH_{j+1}=H_j$. 

Pass to the completed trait. Grothendieck existence algebraizes
the resulting flat sheaf $H$. For a projective tame stack, use a generating bundle to identify sheaves with modules over its coarse endomorphism algebra, then apply projective existence to the module, its action and the action identities. The compatible maps $E_0\to H_j$ algebraize by formal functions for $R\operatorname{Hom}(E_0,H)$ and the surjection from degree-zero cohomology of its derived inverse limit to the inverse limit of degree-zero cohomologies. The special arrow is the wall quotient with chamber kernel. By openness for its two factors, the generic arrow is a nonzero wall quotient over the completed fraction field. This contradicts geometric stability.

For wall subobjects use the companion triangle $E_i\to E_{i+1}\to \iota_*B_i$. Under the shifted dual $D_R=R\mathcal Hom(-,\mathcal O)[2]$ the quotient of $D_RE_i$ by $D_RE_{i+1}$ is $\iota_*D_kB_i$, by the dualizing shift of the Cartier fibre. A pure curve sheaf on a smooth threefold is Cohen--Macaulay of codimension two, so $D_kB_i$ is an ordinary sheaf. The same formal argument algebraizes the dual quotient. Dualizing back gives a flat sheaf near the special fibre by the fibre criterion for perfect complexes and openness of purity. The special inclusion has chamber quotient, which persists by openness and gives the forbidden generic subobject.

\smallskip\noindent\emph{The framed model.}
For a fixed generic framed point, its underlying geometric isomorphism
class is invariant because the subtorus surjects onto $T$. Lift the rigidified generic point after a finite field extension and use the weak model just obtained. For a rank-zero underlying object use the assumed invariant sheaf reduction. Extend vertex lattices in reverse topological order, shrinking each source so all its maps land in the chosen targets. Ordinary vertices, carrying the prescribed framing-functor lattices, are sinks. Relations persist by flatness.

This produces a framed model on which the secondary stability test
can fail at the closed point. Normalize the secondary numerator by the positive additive function $r+d+\sum_i e_i$, with $e_i$ the auxiliary dimensions, to compare destabilizers. The finite numerical tests give a maximal slope $c$ and, among the
subobjects of slope $c$, a largest denominator. The sum of two such
subobjects has slope $c$ by the subobject inequality applied to their
intersection and sum. Hence the largest one is unique. Its quotient
has maximal slope strictly below $c$, as one sees by taking inverse
images. Uniqueness descends the maximal subobject from the algebraic
closure of the residue field. Its inclusion and quotient have unique
descent data inside the fixed diagram. The same argument applies to
the maximal wall factors above.

Modify along that quotient both in complexes and in vertex lattices. The framing functor carries the modification triangle to the expected elementary transformation by exactness, base change and the projection formula for the closed fibre. The new special diagram is an extension of the old maximal destabilizer by its quotient. The maximal slope cannot increase. At equal slope $c$ compare the new maximal destabilizer with its
predecessor. The kernel lies in the preceding quotient, whose maximal
slope is strictly below $c$. A nonzero kernel would force the nonzero
image to have slope greater than $c$ inside the preceding semistable
destabilizer. The image cannot vanish, since the new destabilizer
would then lie in that quotient. Thus the comparison is injective.
Only finitely many slopes and denominators occur. Once both stabilize
the injection is an isomorphism, by positivity of the denominator on
a nonzero cokernel. Indeed let $B_{i+1}$ and $B_i$ be the consecutive maximal
destabilizers, and $Q_i$ the preceding quotient. The composite
$B_{i+1}\hookrightarrow (E_{i+1})_s\twoheadrightarrow B_i$
is now invertible. Its inverse splits
$0\to Q_i\to(E_{i+1})_s\to B_i\to0$. Consequently
$Q_i\to(E_{i+1})_s/B_{i+1}=Q_{i+1}$ is invertible too.
Multiplication by $t$ induces these comparisons on consecutive
graded terms. Thus persistence gives compatible flat quotients over
all $R/(t^j)$ as above.

At total rank zero or $-1$, at least one underlying term of the
destabilizing sequence is a sheaf. Algebraize this term as a formal
quotient, using its dual in the subobject case. The term can be zero
if the destabilizer occurs entirely at auxiliary vertices.
At an auxiliary vertex let $V^j\subset V^0$ be the lattice after
$j$ modifications, restarting at stabilization. The inclusions
$t^jV^0\subset V^j\subset V^0$ give the quotient $V^0/V^j$ of
$V^0/t^jV^0$ and its kernel. These are the vertex terms of the
same modified diagrams. They are compatible at successive orders
by the graded isomorphisms above and algebraize over the completion.
In the case of a dualized sheaf subobject the algebraized sheaf is
dualized back before taking its framing. Exactness and base change
identify the resulting framing sequence at each order with that of
the modified diagram. Each incidence equation therefore vanishes
modulo every power of $t$ and hence over the completed trait. Its
generic fibre then has the same charges, dimensions and destabilizing
inequality. Geometric generic stability rules this out even after extending to
the completed fraction field. Completion was used only to exclude
persistence. The finite sequence of modifications gives the stable
model over the trait on which it started.

\smallskip\noindent\emph{Uniqueness and fixedness.}
For two stable models of the same object scale a generic isomorphism until it has nonzero reduction. Indeed the degree-zero relative Hom is finite over $R$. In the long exact
sequence for multiplication by $t$, negative Hom vanishing on the
special fibre makes this module torsion-free, and its reduction
injects into the special Hom. For diagrams use the kernel of the arrow compatibility equations in the product of the underlying Hom and vertex Hom modules. This kernel is saturated since their target is torsion-free. A nonzero morphism of stable objects of the same class and slope is invertible, so this limit is an isomorphism. For maps to the rigidification, lift the two models locally on a
common faithfully flat trait cover which trivializes their scalar
gerbes. A generic isomorphism there exists after trivializing a line
over the fraction field. Its scaled extension gives equality in the
rigidification, which descends. This proves separatedness. For a
subtorus $H$ under consideration, compare the action and projection
on $H\times\operatorname{Spec} R$ applied to the stable limit. The
two maps agree on the schematically dense generic fibre, hence agree
everywhere by separatedness. The limit thus factors through the fixed
space. Finite type, separatedness and existence after trait extension
give properness by the valuative criterion.
\end{proof}

\subsection{Propagation from the PT endpoint}
To use the proposition we need a starting chamber and reduction for
each type of invariant sheaf removed in the torsion decomposition.
For fixed charge the ordinary slope path starts at PT. To check the
large-cutoff argument of \cite[Lemmas~7.2, 7.10]{BCR} in the open
threefold, write $H^{-1}E=I_Z$. Lemma~\ref{lem:windows} gives
$e(\O_Z)\ge c_d$, so $e(H^0E)\le e(v)-c_d$. If the cutoff exceeds
both zero and $e(v)-c_d$, even one positive-dimensional factor of
$H^0E$ would exceed this budget, since its slope is at least the
cutoff and its multiplicity is positive. Thus $H^0E$ is punctual and
the remaining orthogonality is the PT test. Conversely the bounded
PT targets have uniformly bounded maximal subslope, and every sheaf
subobject of a PT complex is detected on the target.

Theorem~\ref{thm:core} puts an invariant PT target and every
invariant pure wall sheaf of multiplicity $d$ on the projective
interior set $P_d$. The PT pair has a model by properness at the
endpoint. For the sheaf choose a thickening of $\pi^{-1}P_d$ whose
ideal kills the generic fibre. Closed pushforward preserves subobjects
and Hilbert polynomials, and Lemma~\ref{lem:stability} realizes this
wall stability by a single modified Hilbert polynomial in the given
charge. Projective semistable replacement there gives a model of the
generic sheaf \cite[Thm.~6.22(2)]{Nironi},
\cite[Thm.~11.1, Rem.~11.2]{GITreplacement}.
These are the two starting inputs of Proposition~\ref{prop:mixed-reduction}.

Induct on $d$, starting with the vacuum at zero. A nonzero wall term leaves a pair of strictly smaller multiplicity. Between the upper PT cutoff of a fixed charge and a given ordinary cutoff there are finitely many walls since the denominators are at most $d$. Descending through them applies Proposition~\ref{prop:mixed-reduction} at each step. For the lexicographic path Lemma~\ref{lem:windows} and Proposition~\ref{prop:ends} give finitely many primary walls, a large-primary PT chamber and the two chargewise tails. Start above the largest primary wall. At each wall the upper secondary tail for the chosen charge is the preceding chamber. The integral secondary denominators are at most $d$, so descending through a finite interval reaches the lower tail and then the next primary chamber. One may enlarge that finite interval to contain any specified secondary cutoff. Smaller residual charges are already covered by the outer induction without a uniform choice of their tails. The argument establishes properness. The resolution property in \cite[Assumption~5.2.6(f$'$)]{KLT} is a separate condition on the resulting spaces.

\subsection{Specialization of a prescribed flag}
Let $E_R$ be the middle object in a given family. A destabilizing
subdiagram on the generic fibre specifies a short exact sequence
$B_K\hookrightarrow E_K\twoheadrightarrow Q_K$ and subspaces at the
vertices. There is one subobject of the underlying $E_K$, even
when several vertex subspaces form a flag. For openness we must
specialize this sequence inside $E_R$ itself. At total rank $-1$ at least one end is a sheaf. A sheaf
quotient extends by relative Quot. A sheaf subobject requires the
additional purity argument below.

\begin{lemma}\label{lem:flag-openness}
On a bounded finite curve wall with finitely many factor types, the
KLT framed stability loci used in Theorem~\ref{thm:finite-curve-wall}
are open of finite type. Here the unframed central loci in ranks zero
and $-1$ are assumed open, and the framing is exact with arbitrary
base change there.
\end{lemma}
\begin{proof}
\emph{Extending a sheaf quotient.}
Let $E_R$ be a central family over a DVR $R$. If a prescribed
central quotient of its generic fibre is a sheaf, the generic epimorphism corresponds to an ordinary
surjection $\mathcal H^0(E_K)\twoheadrightarrow F_K$, where $K$ is
the fraction field. For the generic open immersion $j$, take the image
of $\mathcal H^0(E_R)\to j_*F_K$. This coherent quotient is
$R$-torsion-free and hence flat. This is the DVR construction for the
relative Quot functor. Top cohomology here commutes with restriction to
the closed fibre since the family has Tor upper bound zero. The kernel
of $E_s\to F_s$ in the triangle belongs to the heart: in rank $-1$
its ordinary $\mathcal H^{-1}$ is unchanged and $\mathcal H^0$ is the
kernel of the ordinary surjection. A rank-one torsion-free sheaf with
trivial determinant has reflexive hull $\O_W$, and the triangle of its
inclusion into the hull places its shift in the extension heart. In
rank zero this is just the ordinary sheaf kernel. Support stays
interior since $\mathcal H^0(E_s)$ has interior support. The two
resulting terms have signed degree zero by constancy of their charges.
Since $E_s$ is central, its degree-zero subobject and quotient are
central by the subobject inequality, so in particular $F_s$ is pure.

\smallskip\noindent\emph{Extending a sheaf subobject.}
Suppose the prescribed subobject is a sheaf $B_K$ and $E_R$ has
rank $-1$. Duality gives a sheaf quotient on the generic fibre.
The point to check is that its flat specialization remains pure. Put $D(-)=R\mathcal Hom(-,\O)[2]$. We recall the point
vanishing criterion of \cite[Lemmas 4.4--4.5]{BCR}. A rank $-1$
heart object $H$ sits in $I_Z[1]\to H\to F$ with $F$ of dimension
at most one. Dualizing this triangle, and using the ideal sequence,
shows that $DH$ has cohomology only in $[-1,1]$. Its degree $-1$
sheaf is a subsheaf of $\O$ with quotient of dimension at most one,
its degree zero has dimension at most one and its degree one is
punctual. This uses the vanishing of sheaf Ext below two for a
curve sheaf and the punctual support of its third sheaf Ext. For a
punctual $P$, put $P^*=\mathcal Ext^3(P,\O)$, so $DP=P^*[-1]$.
Then $\operatorname{Hom}(P,H)=\operatorname{Hom}(\mathcal H^1(DH),P^*)$.
Thus $DH$ again belongs to the heart whenever $H$ has no punctual
subobject. Moreover $DH$ has no punctual subobject since
$\operatorname{Hom}(H,P^*[-1])=0$. Central objects have this
vanishing by strict positivity of punctual degree. These arguments
preserve the interior condition. A pure curve sheaf is Cohen--Macaulay
and its dual $D$ is again a pure sheaf.

Dualizing the generic exact sequence therefore gives a sheaf quotient
of $DE_K$ with target $DB_K$. Extend this quotient of top cohomology
on the projective compactification as above, writing $Q$ for its
special fibre and $T_0\subset Q$ for the maximal punctual subsheaf.
Set $Q'=Q/T_0$. The kernel $H$ of $DE_s\to Q'$ belongs to the
interior heart by the same ordinary kernel calculation. It has no
punctual subobject, being a subobject of $DE_s$. Dualizing the
result gives a heart subobject $DQ'\hookrightarrow E_s$ with
quotient $DH$. In the charge lattice
\[
 [DQ']=[B_K]+[T_0^*].
\]
Indeed $Q$ is the flat specialization of $DB_K$ and $DT_0=T_0^*[-1]$.
Here $b_v(B_K)=0$ because the prescribed flag lies in the central
category. Every nonzero punctual sheaf has strictly positive
$b_v$, including $T_0^*$. Thus the subobject $DQ'$ would violate
the wall inequality for the fixed middle term $E_s$ if $T_0\ne0$.
This proves that $Q$ is pure. Dualizing
the flat quotient over the trait now extends the entire prescribed
subobject and quotient. Relative duals commute with base change
by perfection, and the sheaf term is flat by the fibre criterion.
The two terms on the special fibre are central as before.

\smallskip\noindent\emph{Adding the vertex subspaces.}
For a destabilizing generic subdiagram, extend its vertex subspaces
in their relative Grassmannians. The underlying sequences just
constructed have exact sequences of framing bundles over the trait.
The composites expressing incidence with the arrows vanish
generically and hence over the trait, since their targets are flat.
All destabilizing numerical inequalities persist by constancy of
charges and vertex dimensions. This proves specialization-closedness
of instability, including a destabilizer with underlying object zero
or all of $E$. The same argument allows equality when testing stability.

Finally the unstable locus is constructible. For each possible
underlying charge, maps between the bounded source and target families
are parameterized by a finite-type relative Hom stack: the relative
Hom complex is perfect, with fibre cohomology vanishing in negative
degrees, hence locally its degree-zero maps are cut out by linear
equations in a vector bundle. The condition that its cone belong
to the required central open is open. Add the finite-type relative
Grassmannians and the closed arrow equations. The images of these
finitely many finite-type loci are constructible. Specialization
closedness can be tested by traits on a finite-type atlas, allowing
finite generic field extensions to define the subdiagram, so the
locus is closed. The open stable quiver locus is of finite type on
the bounded collection. Stable diagrams have only scalar automorphisms
by the stability inequality, giving the rigidified algebraic space.
\end{proof}

\section{The index identity at a single wall}\label{sec:finite-curve-wall}
Crossing a single slope changes which equal-slope sheaves may occur
in a pair. For $\kappa\ne1$ this change has a formula in primary
indices. The sheaf factors can themselves be strictly semistable.
Their coefficients come from the semistable invariants of
\cite[Thm.~5.2.7]{KLT}; after framing, their contribution to a pair
is computed by the wall formula of \cite[Thm.~5.2.9, Prop.~6.1.2]{KLT}.

Use the central category $\mathcal D$, signed degree $b_v$ and
multiplicity $d$ of Section~\ref{sec:mixed-proper} for a fixed full
rank $-1$ charge $v$. Write $P_{h-},P_{h+}$ for the indices of pairs without insertions
at cutoffs just below and above an ordinary wall $h$, or just below
and above its secondary cutoff at fixed primary slope. Define the signed quantum integer
\[
 [m]_\kappa=(-1)^{m-1}\frac{\kappa^{m/2}-\kappa^{-m/2}}
                                  {\kappa^{1/2}-\kappa^{-1/2}}.
\]
\begin{theorem}\label{thm:finite-curve-wall}
Suppose the wall and its adjacent chambers are open on the compactified
moduli described in Theorem~\ref{thm:wall-obstruction}. Assume finitely
many full charges divide $v$ in the effective monoid of $\mathcal D$,
that their central loci are bounded, and that the semistable-reduction
hypotheses of Proposition~\ref{prop:mixed-reduction} hold for these
charges. Use the equivariant compactification and framings of
Proposition~\ref{prop:wall-frames}. Then the rank-zero semistable
invariants $J_h(a)$ of \cite[Theorem 5.2.7]{KLT}, evaluated at the
unit, give
\begin{equation}\label{eq:audited-finite-wall}
 P_{h+}(v)=\sum_{v=v_0+a_1+\cdots+a_j}
 \frac{P_{h-}(v_0)}{j!}\prod_{i=1}^j
 \big[\chi(a_i,v_0+\textstyle\sum_{k<i}a_k)\big]_\kappa J_h(a_i).
\end{equation}
The sum is over ordered decompositions with a single rank $-1$ term
$v_0$ and nonzero wall sheaf classes $a_i$. Here $\chi$ is the ordinary
Euler pairing. The empty word contributes $P_{h-}(v)$.
The $J_h(a)$ are invariant under simultaneous coarse line-bundle twist
of the charge and stability condition whenever the same hypotheses hold.
\end{theorem}
\begin{proof}
\emph{Restricted stacks and their phases.}
Removing a wall sheaf from a pair preserves $b(v)$, since its
$b$-degree is zero. In particular all residual pairs use the same
central category $\mathcal D$ and the same positive rank function
$D=r+d$. If $v$ is ineffective, both sides vanish: any effective
summands on the right would have effective direct sum. Otherwise use
as permissible classes the nonzero effective divisors of $v$ in
$\mathcal D$. Each has rank zero or $-1$. A sum is permitted precisely
when it again divides $v$, and every summand of a permitted class is
permitted. A direct sum has interior defect and the prescribed boundary
condition precisely when its summands do. For this assertion in
families we use the determinant identifications of
Theorem~\ref{thm:wall-obstruction}. Thus the geometric stacks form the
restricted system of \cite[Assumption~5.2.4]{KLT}.

On all of $\mathcal D$ give rank-zero classes phase $t$ and negative
ranks phase zero, for $-1\le t\le1$. Each short exact sequence obeys
weak seesaw. Rank-zero objects form a Serre subcategory. For $t>0$
remove the largest rank-zero subobject, and for $t<0$ remove the
largest rank-zero quotient; these exist by finite length and give
the Harder--Narasimhan filtrations. The constant central phase weakly
dominates both sides. For a permissible pair a noncentral semistable
object is stable: a proper split contains a sheaf, whose phase differs
from the pair's. For positive $t$ the test excludes wall subobjects,
which is the lower cutoff; for negative $t$ it excludes wall quotients,
which is the upper cutoff. This follows from the two torsion
decompositions, since $b=0$ exactly for the central sheaf factors.
A central pair is simple precisely when it passes both tests. For a central sheaf simplicity means stability for the chosen ordinary or lexicographic slope. This identifies the
required open loci; their finite type follows from boundedness.

\smallskip\noindent\emph{The numerical hypotheses of wall crossing.}
It remains to check the restrictions in
\cite[Assumptions 5.2.6 and 5.2.8]{KLT}. Use $D$ as the positive
rank function, and take no inert classes. The two strict inequalities
in Assumption 5.2.6(e$'$) cannot occur: at $t=0$ all phases agree;
away from zero a permissible equal-phase split has rank zero on both
sides and all its subquotients again have rank zero. The divisor convention and the family test above verify the closure
and Cartesian sum conditions in Assumption~5.2.6(g). To verify
Assumption~5.2.8(b$'$) one must separate the two phases in a proper
split by an additive function. At a noncentral chamber and permissible
total $w$ of rank $-1$, take
\[
 \lambda_w(x)=\operatorname{sgn}(t)\big(D(x)-r(x)D(w)\big).
\] It vanishes on $w$ and has
the sign of the phase difference on either side of every proper split.
For a sheaf total use zero. The central category is of finite length
also for the auxiliary Artinian hypothesis.

\smallskip\noindent\emph{Auxiliary spaces and their stability tests.}
Use the single jet functor of Proposition~\ref{prop:wall-frames}
covering this finite collection, including every equal-phase
subquotient. The symmetric obstruction morphisms are given by
Theorem~\ref{thm:wall-obstruction}, and the master roots by
Proposition~\ref{prop:wall-root}. In the central category the KLT
one-framing, two-framing and flag stability conditions give a secondary
test on subdiagrams \cite[(70), (76), (89), (143)]{KLT}. For a diagram
of nonzero underlying total $u$ and dimension vector $\mathbf e$, set
$A(x,\mathbf f)=s_0\lambda(x)+\mathbf w\cdot\mathbf f$, with parameter
$s_0$ and weights $\mathbf w$ as in the respective tests. If both
underlying terms of a proper split are nonzero, comparing their two
slopes amounts to taking the sign of the additive numerator
\[
 D(u) A(x,\mathbf f)-D(x) A(u,\mathbf e).
\]
When the subobject or quotient is purely auxiliary, (89) and (143)
put a zero auxiliary weight at the lower infinite phase. Replacing
$\mathbf w$ by $\mathbf w-\epsilon\mathbf1$ for small $\epsilon>0$
implements this convention in the same numerator, both for subobjects
and for quotients. There are finitely many permissible charges and
dimension subvectors. We may preserve all originally strict comparisons
and then take rational weights. In the total classes where stable equals
semistable this gives exactly the required locus: at a stable point all
tests are strict, and every other point has a strict destabilizing
test. For a purely auxiliary total the test compares the ordinary
weighted averages on the two subrepresentations.

We spell out the fixed spaces in the two KLT assumptions. All
(semi)stable spaces in this list are scalar rigidified, and the
master spaces are restricted to the permissible stacks.
\begin{itemize}
\item Assumption~5.2.6(f$'$) requires the $T$-fixed unframed
space in every class with stable equal to semistable, the $T$-fixed
single-framing space of \cite[Def.~3.1.2]{KLT}, and the $T_w$-fixed
space of the two-framing master of \cite[Prop.~3.2.4]{KLT} for every
pair of framings and every $w=\mu z^n$ with $n\ne0$.
\item Assumption~5.2.8(c$'$) also requires the $T$-fixed chain-quiver
spaces at the parameters $\tau_x^s$ in every class and dimension
vector with stable equal to semistable, and the $T_w$-fixed loci of
the flag master in the proof of \cite[Prop.~4.5.3]{KLT}, for all the
same mixed weights. Its extra relation is a zero composite of two
arrows and survives all the lattice modifications.
\end{itemize}
The flag relation also respects the smooth framing construction.
Write it as $\rho_0\rho_{b-1}=0$ in the notation of
\cite[proof of Prop.~4.5.3]{KLT}. At the master parameter $x=0$,
a line in $\ker\rho_{b-1}$ generates a purely auxiliary subdiagram
at vertex $b-1$ and possibly the added one-dimensional vertex. Its
weight is at least $\mu_{b-1}-\epsilon>0$, so the first component
of its phase is $+\infty$ by \cite[(89)]{KLT}. Stability excludes
it. Thus $V_{b-1}\to V_b$ is a subbundle inclusion in families, and
$\rho_0$ varies in $\Hom(V_b/V_{b-1},V_0)$. This is the vector
bundle description of \cite[\S\S6.2.5--6.2.6]{KLTv}. The other
arrows are free bundle maps before restriction to the stable open.

In both masters $S$ scales an auxiliary arrow and acts trivially on
the underlying object. Localization on the full torus uses the closed
subspace $M^{T\times S}\subset M^{T_w}$. Localization in stages on
each $M^{T_w}$ is what gives pole cancellation
\cite[Def.~2.6.3, Lem.~2.6.4]{KLT}.

Lemma~\ref{lem:flag-openness} gives finite-type stable opens over
the bounded central stacks. Proposition~\ref{prop:mixed-reduction}
then gives the valuative tests for the geometric and mixed fixed
spaces on the list. This includes a stable unframed class, by
omitting the auxiliary vertices. In a noncentral rank $-1$ chamber
the underlying pair is stable, and an equal-phase subdiagram has
underlying object zero or the entire pair. The remaining tests give
relative quiver GIT over its scalar gerbe. After basing the auxiliary
vertices the arrows are affine. Invariants of their scalar changes
of basis are constant on each fibre, since the weights of an
acyclic quiver admit a strictly increasing ordering along arrows
towards its framing sinks. The quotient at the stability character
is therefore projective over the rigidified pair space. Its fixed
locus for any listed subtorus is closed over the proper $T$-fixed
base. Purely auxiliary totals give projective quiver quotients by
the same argument over a point. Rank-zero underlying sheaves use the
central tests. Finally Proposition~\ref{prop:wall-frames} supplies
the resolution property on the fixed spaces, and
Proposition~\ref{prop:wall-root} supplies the root for localization
in stages.

\smallskip\noindent\emph{Expansion of the wall-crossing operator.}
The restricted hypotheses now give semistable invariants and the
wall formula by \cite[Thms.~5.2.7, 5.2.9]{KLT}.
For the simple-type formula of \cite[Def.~6.1.1, Prop.~6.1.2]{KLT},
take the two sets of classes to be pairs and sheaves in $\mathcal D$.
Adding a sheaf preserves pair rank. Every effective decomposition of
a pair contains exactly one pair. The two phases exchange order at
$t=0$. Thus the KLT operator from negative to positive $t$ acts by
the exponential of right brackets with wall sheaves
\cite[Prop.~1.4.2, (12)]{KLT}.

The cutoff $h$ increases in the opposite direction. Write $Z_h$ for
the sum of the operational wall sheaf classes, keeping only effective
divisors of $v$.
The inverse of $\exp([\,\cdot\,,Z_h])$ is
$\exp([Z_h,\,\cdot\,])$ by antisymmetry. The $j$th term therefore
forms $j$ successive left brackets and carries the factor $1/j!$.
By rigidity \cite[Prop.~2.3.12]{KLT}, evaluation on the unit
multiplies the two scalar indices by the signed quantum integer of
the rank of their bilinear complex. Each new left input is a sheaf,
so this complex is ordinary derived Hom on proper support.
At step $i$ its rank is
$\chi(a_i,v_0+\sum_{k<i}a_k)$, giving the sign and order in
\eqref{eq:audited-finite-wall}. Each sheaf has positive multiplicity,
so only terms with $j\le d(v)$ enter this fixed charge.

The rank-zero invariant depends only
on its own effective summands by the inductive uniqueness statement
of \cite[Theorem 5.2.7]{KLT}. Tensoring by a coarse line transports
that entire sheaf category, its Homs and its stability. Compare the
transported and chosen framings by the two-framing construction on
these same bounded sheaf stacks; Proposition~\ref{prop:mixed-reduction}
provides the mixed properness for both. Framing independence gives
the last assertion.
\end{proof}

\section{When the torus preserves the volume}\label{sec:numerical}

Suppose $\kappa=1$. The signed quantum integer at a crossing then has
the well-defined value $(-1)^{m-1}m$. The semistable sheaf invariant
multiplying it in Theorem~\ref{thm:finite-curve-wall} is defined after
inverting equivariant Euler factors. Such a factor can vanish on the
volume-preserving torus, so a specialization of the sheaf coefficient
requires a separate argument. We compute the primary indices at the
geometric endpoints by the Behrend function. Between the endpoints
we use Behrend-weighted pair counts and the numerical Hall bracket.
This gives the finite identities needed for rationality over $\Q$.

\subsection*{The endpoint index}
Let $P$ be a separated finite-type scheme with a $T$-equivariant
two-term symmetric obstruction theory of trivial duality character.
Assume virtual localization holds and $P^T$ is projective. Write
$\nu_P$ for the intrinsic Behrend function. The primary index is the integer
\begin{equation}\label{eq:cy-primary}
 \chi_T(P,\widehat{\mathcal O}^{\mathrm{vir}})=\chi_c(P,\nu_P).
\end{equation}
Indeed, on a connected fixed component $D$ a generic cocharacter
orders the moving weights. By symmetry the moving virtual tangent
class is $V-V^\vee$, where $V$ is the positive part. The moving cotangent determinant has root $(\det V)^{-1}$.
The whole moving contribution is therefore
\[
 (\det V)^{-1}\frac{\lambda_{-1}(V)}{\lambda_{-1}(V^\vee)}
       =(-1)^{\operatorname{rk}V}.
\]
Indeed each line weight contributes its negative to the quotient of
Euler classes. Multiplicativity gives the identity for a virtual bundle.
The fixed theory is symmetric of virtual dimension zero. Virtual Riemann--Roch in dimension zero gives
$\chi(D,\O_D^{\vir}\otimes J)=\operatorname{rk}(J)\deg[D]^{\rm vir}$
\cite[Cor.~3.7]{FG}. The fixed determinant root has rank one.
Behrend's degree formula for a proper scheme with symmetric obstruction
theory identifies the degree with $\chi_c(D,\nu_D)$
\cite[Thm.~4.18]{Behrend}.

At a closed point $x\in D$, duality identifies the obstruction space
with the dual tangent space. Thus $\operatorname{rk}V$ is congruent
modulo two to $\dim T_xP-\dim T_xD$. Li and Qin's fixed-locus identity
gives $\nu_P|_D=(-1)^{\operatorname{rk}V}\nu_D$
\cite[Thm.~C]{LiQin}. For higher-rank $T$ apply their result successively
to the coordinate subtori with the induced fixed symmetric theories.
Each invariant constructible level set of $\nu_P$ has the same Euler
characteristic as its fixed locus. Stratify the complement by geometric
quotients. Every orbit in a fibre is a positive-dimensional torus
and has Euler characteristic zero.
Summing the contributions of $D$ proves \eqref{eq:cy-primary}.

\subsection*{The hypotheses at the pair spaces}
Equation~\eqref{eq:cy-primary} uses a symmetric theory on a scheme
with projective fixed locus. Proposition~\ref{prop:mixed-reduction}
already gives proper fixed loci for the unframed chambers, starting
from PT. This part of the reduction uses no jet framing, so it also
covers a proper threefold with empty boundary. The PT and Hilbert
schemes in a full charge are open in projective moduli schemes for
their Hilbert polynomial. We check the corresponding assertion for BS.

On a smooth projective envelope of $Y$, let $r$ be multiplicity for
a very ample line. Write $h$ for degree against a line $B$ extending
$f^*A$ by closure of a Cartier divisor. A BS target of $h$-degree zero
has section image and cokernel in $\mathcal T_f$. Its target lies in
both $\mathcal T_f$ and $\mathcal T_f^\perp$, hence is zero, giving
the vacuum point. Otherwise fix $R=r(F)>0$ and $n=\chi(F)$. For
rational $0<\delta<1/R$ and a positive integer $M$ set
\[
 b(G)=\chi(G)+\delta r(G)-Mh(G).
\]
Twist both source and target by $B^{-M}$ and take the positive constant
coherent-system parameter $-b(F)$, increasing $M$ to make it positive.
The augmented reduced Hilbert polynomial is $k-\delta$. By
\cite[Def.~2.22, Rem.~2.23]{Lin} stability is tested on subsheaves
of $F$ and on quotients of $Q=\operatorname{coker}s$. The two
semistable inequalities are $b(G)\le0$ and $b(G)\ge0$, respectively.

We can choose $M$ uniformly in this charge. The section image
$\O_Z$ has $\chi(\O_Z)\ge c_R$ by Lemma~\ref{lem:windows}.
Thus $\chi(Q)\le n-c_R$, and $b(Q)\ge0$ forces $h(Q)=0$ as soon
as $M>n-c_R+1$. On a contracted curve sheaf the number
$\delta r(G)$ lies strictly between zero and one. The two
inequalities there become $\chi(G)<0$ on subsheaves and
$\chi(G)\ge0$ on quotients of $Q$. A punctual subsheaf is excluded
by its positive length. As proved in Section~\ref{sec:dt-normalizations},
a contracted sheaf lies in $\mathcal T_f$ exactly when every quotient
has nonnegative Euler characteristic. Its slope filtration therefore
identifies the two tests with $F\in\mathcal T_f^\perp$ and
$Q\in\mathcal T_f$.

Conversely the BS targets are bounded by Lemmas~\ref{lem:stability}--\ref{lem:windows}
and Proposition~\ref{prop:ends}. Choose $M$ also larger than
$h^0(F)+1$ on this family. A noncontracted subsheaf $G$ has
$h(G)\ge1$ and $\chi(G)\le h^0(F)$, so satisfies $b(G)<0$.
All comparisons with nonzero sheaves are strict where required, by
integrality and $0<\delta<1/R$. The interior nonzero-section locus
in this charge of Lin's stable scheme \cite[Thm.~1.1]{Lin}
is the BS space. It is quasi-projective, hence its proper fixed scheme
is projective.

At each stable endpoint the tangent of the derived determinant fibre is the trace-free endomorphism complex shifted by one. Stability kills the trace-free endomorphisms, and Serre duality kills their degree-three duals. The supported Serre pairing comes from the equivariant shifted symplectic form constructed below. Its truncation gives the symmetric obstruction theory \cite[\S3.2]{PTVV}. On its projective fixed scheme one can resolve the moving complex by bundles weight by weight. The index is given by the fixed-scheme expression in the introduction. For a one-parameter action this is also the virtual localization formula of \cite[Thm.~3.3]{Qu}. Equation~\eqref{eq:cy-primary} uses only this expression.

The determinant root used in \eqref{eq:cy-primary} exists also when
the envelope has no boundary. With determinant-trivialized representatives on the square of the endpoint, take the bilinear determinant line
\[
 \det Rp_*R\mathcal Hom(E_1,E_2)\otimes(\det R\Gamma\O_W)^{-1}.
\]
Its restriction to the diagonal is the trace-free determinant. To see that it is invariant under exchange of factors nonequivariantly, embed $\O_W(-D)$ in both $\O_W$ and $K_W$ by clearing the volume poles in the boundary. The cokernels are supported where each normalized object is the shifted vacuum. The resulting correction in comparing $R\mathcal Hom(E_1,E_2)$ with its canonical twist is therefore identical to that for $\O_W$. It cancels in the displayed quotient, after which Serre duality exchanges the two factors. For an empty boundary the volume already identifies the two twists. The diagonal and equivariant Kummer argument of Proposition~\ref{prop:wall-root} supplies the root on the geometric double cover of $T$.

\subsection*{A shifted symplectic form on the wall stack}
We need the Behrend function on strictly semistable objects as well.
Bu's numerical integral identity applies to the classical truncation
of a $(-1)$-shifted symplectic stack \cite[\S4.3.1, Thm.~4.3.3]{Bu}.
The proper envelope $W$ need only carry a volume form on the open $U$.
The following construction explains how to integrate the form using
the proper support of the deformation complex.

In rank zero take the derived open of universally gluable perfect
complexes supported in the interior. In rank minus one take the
corresponding open of the derived fibre of
$\det:\mathbf{Perf}(W)\to\mathbf{Pic}(W)$ over the trivialized line,
with universal complex $E$ a shifted line near the boundary. Denote
either derived stack by $M$. Pull the canonical closed two-form on
$\mathbf{Perf}$ back along the classifying map of $E$ on $W\times M$
\cite[Thm.~2.12]{PTVV} and take its part relative to $W$.
On $U\times M$ multiply by the volume form. On the open where $E$
is zero, or a shifted line, take zero. These prescriptions agree up to
a specified homotopy on the overlap: in rank minus one the determinant
trivialization identifies that line with $\mathcal O[1]$, since the
determinant of a shifted line is its inverse. Pullback from this
constant perfect complex gives the zero relative form.

Descent at each finite Hodge truncation and then passage to the
inverse limit give a closed form relative to $W$ with values in $K_W$.
On each affine derived test of $M$, its de Rham components on the
product push forward with coefficient complex $R\Gamma(W,K_W)$.
Taking the trace $R\Gamma(W,K_W)\to\mathbb C[-3]$ commutes with
the de Rham differential in the test direction. Integration lowers
the degree of the original closed two-form from two to minus one. Its tangent pairing is the Serre pairing on
$\operatorname{RHom}(E,E)[1]$ in rank zero and on its trace-free
summand in rank minus one, by the differential of determinant
\cite[Prop.~3.2]{STV}. On an orbifold the same supertrace calculation
on strict local resolutions descends, as in the proof of
Theorem~\ref{thm:wall-obstruction}. The relevant endomorphism sheaf complex is
supported in $U$, where the volume trivializes its canonical twist.
Serre duality consequently proves nondegeneracy on each fibre and
hence on the perfect tangent complex.

The ordinary unrigidified wall stack allows the determinant to be
a line from the base. Restore this line by taking the product of the
rank-minus-one derived fibre with the shifted cotangent stack
$T^*[-1]B\mathbb G_m$ with its canonical form \cite[Thm.~2.4]{Calaque}. Its truncation is
$B\mathbb G_m$ because the cotangent fibre coordinates have degree
$-2$. Tensoring a family by its base line, with the inverse tensor
operation as inverse, identifies this truncation with the desired
stack on all test schemes. Fixing a determinant only at geometric
points would leave extra infinitesimal Picard directions.

\subsection*{Extension spaces and the sign of a wall}
At a finite curve wall the central category of
Section~\ref{sec:mixed-proper} is abelian of finite length. For the
DT walls, Section~\ref{sec:dt-normalizations} establishes the
corresponding length and boundedness assertions for diagrams. Throughout we only bracket two sheaves
or a sheaf and a pair, as in \cite[Rem.~5.9]{BCR}.

The fixed-charge central loci are bounded opens by
Lemmas~\ref{lem:stability} and~\ref{lem:windows} and the diagram
description below. A composition series gives a Rees degeneration
to a sum of simples. Hence every closed object is polystable and its stabilizer is a
product of general linear groups. The diagonal is affine: maps
between two families are a kernel of vector bundles locally on the
base, by relative perfection and negative Ext vanishing. Inverse
pairs of maps form the closed locus in the two Hom spaces defined by
both compositions being the identity. These descriptions apply on
the determinant fibre as well. The local quotient criterion of \cite[\S2.2.5]{Bu} gives the
\'etale local presentations needed in Bu's numerical theorem.

Let $A,B$ be central objects. Give the two summands of $A\oplus B$
weights $1,0$. A family with this grading splits into its weight
pieces; thus the corresponding open of the classical graded stack
is the product of the two factor stacks, including on nonreduced
bases. To see this with the prescribed determinant, observe that a
family of sheaves with fibrewise support in codimension at least two
has canonically trivial determinant. Its trivialization off the support
and the inverse trivialization extend uniquely by relative depth two
of the smooth ambient family. Normalizing the determinant subtracts
the weight of the rank-minus-one summand from both weights. Their
difference is unchanged, and the missing scalar is restored by the
base-line factor. These facts identify the intrinsic Behrend function
on the graded stack with the product of the two functions.

Write $e_{AB}=\dim\Ext^1(A,B)$ and $h_{AB}=\dim\Hom(A,B)$.
The filtered objects with these two graded pieces and identified ends
are extensions $0\to A\to E\to B\to0$. Multiplication by the
Rees parameter recovers the filtration, and the extension in turn
defines its Rees family. Extension classes form $\Ext^1(B,A)$.
Their additive stabilizer $\Hom(B,A)$ has class $\mathbb L^{h_{BA}}$
and Euler characteristic one. The grading scales a nonzero extension
with weight one. Thus the projectivized integral in Bu's theorem
is the integral of $\nu(E)$ over $\mathbf P\Ext^1(B,A)$.
Denote this integral by $I(B,A)$. At a split filtration the
tangent complex consists of the filtration-preserving endomorphisms
shifted by one. Indeed each allowed weight contributes precisely one
invariant monomial on the Rees affine line. Reversing the filtration
interchanges the two off-diagonal blocks. The two orders therefore
differ by $e_{BA}-e_{AB}$ in cotangent $H^0$ dimension and by
$h_{BA}-h_{AB}$ in cotangent $H^1$ dimension. The determinant
correction has only weight zero. For total rank zero or minus one at least one factor is a sheaf.
Serre duality on its support gives
$\chi(A,B)=h_{AB}-e_{AB}+e_{BA}-h_{BA}$.
Thus the parity in Bu's product identity is $\chi(A,B)$.
The two formulas of \cite[Thm.~4.3.3]{Bu} give
\[
 \nu(A\oplus B)=(-1)^{\chi(A,B)}\nu(A)\nu(B),\qquad
 I(B,A)-I(A,B)=(e_{BA}-e_{AB})\nu(A\oplus B).
\]

The proof of \cite[Thm.~5.5]{BCR} integrates the Hall bracket
once the Behrend function obeys these two identities. Here they hold
on the prescribed determinant stack, and its central category contains
all extensions appearing at this wall. Its initial
pair factor lies in an adjacent chamber and the successive factors are
equal-slope sheaves. At the stable endpoints the scalar gerbe contributes
the same minus sign on both sides by smooth pullback of the Behrend
function. Thus the result applies to the weighted Euler characteristics
of the rigidified pair spaces.

To integrate the equal-slope sheaf stack $\mathcal W$ we use the
no-poles theorem. Its ambient exact linear algebraic stack can be
constructed on the projective envelope of $Y$. Complexes with
interior support form an open there because the boundary is proper.
Within that open, require the relative Fourier--Mukai transform to
have Tor-amplitude zero over the base and support of fibre dimension
at most one. These conditions are open by relative perfection and
upper semicontinuity of dimension on the proper support. They give
exactly the flat interior curve and point sheaves on $\X$.

Direct sums, summands and extension triangles preserve this open,
and negative Ext groups between its sheaves vanish. On interior
supports the envelope computes both relative Hom and the stacks of
exact triangles. This verifies \cite[Assumption~B.1, Prop.~B.4]{BCR}.
Now $\mathcal W$ is closed under direct sums and summands since all
its sheaves are semistable of one slope. Its piece in each charge is
open of finite type, and each total charge has only finitely many
decompositions into nonzero wall classes. These are the conditions of
\cite[Def.~6.7]{BCR}. Hence $(\mathbb L-1)\log[\mathcal W]$ is a
regular Hall element by \cite[Thm.~6.8]{BCR}.

The bounded central and adjacent pair loci of each charge supply
the remaining finite-type condition in \cite[Def.~6.9]{BCR}. We can
therefore integrate the torsion decomposition charge by charge as in \cite[Lem.~6.6, Thm.~6.10]{BCR}. The result
is the exponential of the bracket with the integrated logarithm.
Define $J$ to be the negative of that logarithm after integration.
BCR's bracket has weight $(-1)^m m$ for $m=\chi(A,B)$, giving
$(-1)^{m-1}m$ with our convention for $J$.
Coarse twist identifies the sheaf stacks and hence their integrated
logarithms. We have obtained the numerical version of
\eqref{eq:audited-finite-wall}. Equation~\eqref{eq:cy-primary}
identifies its endpoint counts with the primary indices.

\section{Summing a wall and continuing its rational function}\label{sec:glue}

At a single wall, equation~\eqref{eq:audited-finite-wall} is a finite
identity in each full charge. Rationality concerns all the point charges
over one curve class at once. Tensoring a sheaf by $A$ shifts its slope
by one, so infinitely many terms come from the twists of one sheaf
charge. For a single twist direction $d$ and a weight $\xi^n$, the sums
$\sum_{n\ge0}(\xi q^d)^n$ and $-\sum_{n<0}(\xi q^d)^n$ expand
$(1-\xi q^d)^{-1}$ in opposite directions.
For several sheaves the order of their slopes matters. Equal slopes
even change the factorial in the wall formula. We first sum the
ordered twists, following the change to successive differences in
\cite[Lem.~2.21]{BCR}, now with torus characters and equal-slope
weights. We then show that the denominator obtained in the ordinary
chamber continues across a primary wall.

\begin{lemma}\label{lem:reciprocity}
Let $L:\Lambda\to\mathbb R$ be linear, and take $d_1,\ldots,d_r\in\Lambda$
with $L(d_i)>0$. Choose $h<\rho_i<h+1$ and set $s_i=\rho_i+n_i$ for
$n_i\in\Z$. For a monotone tuple $s$, let $b(n)$ be the product of
$1/m!$ over its maximal runs of $m$ equal entries. Suppose $W(n)$ is
a finite sum of terms $\xi(n)p(n)$ over a characteristic-zero field,
where $\xi$ is a character of $\Z^r$ and $p$ is a polynomial. Then
\[
 \sum_{h<s_1\le\cdots\le s_r} b(n)W(n)q^{\sum_i n_id_i},
 \qquad
 (-1)^r\sum_{h>s_1\ge\cdots\ge s_r} b(n)W(n)q^{\sum_i n_id_i}
\]
are the $L$- and $(-L)$-expansions of one rational function.
\end{lemma}
\begin{proof}
First work with independent variables $x_i$ and monomial
$\prod_i x_i^{n_i}$. Fix the consecutive blocks $B_1,\ldots,B_k$
of equal slopes in an increasing tuple. On $B_j$ all the $\rho_i$
must have the same value $a_j$, since they lie in an interval of
length one. The common integer shift on the first block is at
least zero. The shift on $B_j$ must exceed the preceding shift
by at least $e_j=\mathbf1_{a_j\le a_{j-1}}$ for $j>1$.
Each unit added to this gap increases every exponent from $B_j$
onward. Put $e_1=0$ and $X_j=\prod_{i\ge\min B_j}x_i$. Summing
each gap independently gives the contribution
\[
              \prod_{j=1}^k \frac{X_j^{e_j}}{|B_j|!\,(1-X_j)} .
\]

Expand each factor in negative powers using
$X^e/(1-X)=-\sum_{l\le e-1}X^l$. The first shift is now negative,
and the new bounds on the successive gaps make the slopes weakly
decreasing. Fix one decreasing tuple. Its strict drops must be block
boundaries. Inside a run of equal slopes, any subdivision is allowed.
If a run of length $m$ is subdivided into $j$ blocks, it acquires a
sign $(-1)^j$ and one inverse factorial for each block. The combined
weight of the run is
\[
 [z^m]\sum_{j\ge0}(-1)^j(\exp z-1)^j
       =[z^m]\exp(-z)=(-1)^m/m!.
\]
Multiplying over all runs gives the asserted $(-1)^r b(n)$.

To insert $p(n)$ apply $p(x_1\partial_{x_1},\ldots,
x_r\partial_{x_r})$ before substituting for the $x_i$. Substitute
$\xi_iq^{d_i}$ for $x_i$, where $\xi_i$ is the value of the character
on the $i$th basis vector. Every suffix monomial $X_j$ now has
positive $L$-degree. Thus its two geometric expansions, with their
derivatives, are defined in the stated completions.
\end{proof}

At an active primary wall the twist directions of all wall sheaves
lie on one line. There can be infinitely many cosets of that line.
The numerical argument of \cite[Lem.~2.22, Thm.~8.29]{BCR} clears
an existing denominator and uses quasi-polynomiality on each line.
Here the equivariant coefficients on a line can carry a character.
A finite recurrence gives the required uniqueness from one tail.

\begin{lemma}\label{lem:gluing}
Suppose $L_-(d)<0<L_+(d)$ for $d\in\Lambda$. Let $U,V$ be series in
the respective completions. Suppose $HU=G$ for Laurent polynomials
$G,H$ with $H\ne0$. If on each coset of $\Z d$ the restrictions of
$U$ and $V$ are opposite expansions of one rational function of
$q^d$, then $HV=G$.
\end{lemma}
\begin{proof}
Choose an origin on each coset and write $z=q^d$. Along that line
regard $U-V$ as a doubly infinite sequence of coefficients.
A Laurent-polynomial denominator for the line annihilates this
sequence, since it takes both expansions to the same numerator.

Fix a line and let $a_n$ be the coefficient of $H(U-V)$ at its
$n$th point. Only finitely many translated lines contribute, one for
each monomial of $H$. The product of their denominators therefore
annihilates $(a_n)$. After shifting it by a monomial, write that
product as $p_0+p_1z+\cdots+p_mz^m$, with $p_0\ne0$. For every $n$,
\[
                     p_0 a_n=-\sum_{j=1}^m p_j a_{n-j}.
\]
On the other hand $H(U-V)=G-HV$ as coefficient arrays.
Here $G$ has finite support, and $HV$ lies in the $L_+$-completion.
Since $L_+(d)>0$, we have $a_n=0$ for all sufficiently negative $n$.
The recurrence gives $a_n=0$ for every $n$. Applying this on every
line proves $HV=G$ with the original denominator $H$.
\end{proof}

\begin{proposition}\label{prop:rational}
Suppose the stability path has the endpoints of
Proposition~\ref{prop:ends} and satisfies the bounds of
Lemma~\ref{lem:windows}. Suppose also that the chamber coefficients
satisfy \eqref{eq:audited-finite-wall} with twist-invariant sheaf
coefficients, using the numerical wall identity of
Section~\ref{sec:numerical} if $\kappa=1$. Then the PT series in each
curve class $\beta$ is the $e$-expansion of a rational function. In a multi-regular
class its $L_\epsilon$-expansion is the BS series. A denominator can
be chosen as a product of binomials $1-\sigma\kappa^{j/2}q^\delta$,
where $\sigma\in\{1,-1\}$, $j\in\Z$ and $0<e(\delta)\le d(\beta)$.
\end{proposition}
\begin{proof}
\emph{Summing the twists of an ordered list.}
Fix an irrational secondary cutoff $h$. In the ordinary stability
path, or at one fixed primary wall, each sheaf twist orbit has a
unique charge with secondary slope in $(h,h+1)$. Fix an ordered list
$a_1,\ldots,a_r$ of such charges and a residual pair charge $v_0$ at
$h$. Twisting the $i$th sheaf by $A^{n_i}$ gives charge
$a_i+n_i d_i$, where $d_i=u([a_i]_1)$. At the $i$th left bracket the
Euler integer is
\[
             \chi\!\left(a_i+n_id_i,\,
                      v_0+\sum_{k<i}(a_k+n_kd_k)\right).
\]
This is affine linear in the $n_k$. Indeed, $d_i=(A-1)a_i$, and
$A$ fixes the point class $d_k$. Hence
$\chi(d_i,d_k)=\chi(a_i,(A^{-1}-1)d_k)=0$, which removes every
quadratic term. If $\kappa\ne1$, the signed quantum integer of an
affine linear function is a linear combination of characters of
$\Z^r$ over $K_T$. Its denominator
$\kappa^{1/2}-\kappa^{-1/2}$ belongs to the coefficient field.
For $\kappa=1$ the weight is an affine polynomial times a sign
character. In both cases the product of bracket weights has the form
$W(n)$ of Lemma~\ref{lem:reciprocity}.

Moving the cutoff up from $h$ adds the sheaves in increasing order
of slope. The exponential at one slope gives $1/m!$ for a block of
$m$ sheaves there. Moving down uses the inverse exponentials in
decreasing order and supplies a minus sign for every sheaf. The
residual pair coefficient is the same in both directions, and the
sheaf coefficients are independent of the twists. After these
coefficients and the monomial of the normalized charges are factored
out, the two contributions are precisely the sums in the lemma.
For the empty list the contribution is just the residual pair.
Lemma~\ref{lem:windows} gives stabilization in each full charge.
Moreover each nonzero sheaf removed decreases the residual curve
multiplicity. Iteration of the finite identity therefore reaches
each stabilized coefficient after finitely many contributing steps.

\smallskip\noindent\emph{One denominator in the ordinary chamber.}
At the ordinary cutoff $h$ the residual pair charges form a finite
set. The positive-multiplicity semistable sheaf charges of bounded
multiplicity form a finite set modulo twist, by
Lemma~\ref{lem:stability}. The list has length at most $d(\beta)$,
since each sheaf contributes positive integral multiplicity.
Thus only finitely many normalized lists and residual charges enter.

For each list the preceding calculation produces factors
$1-X_j=1-\sigma\kappa^{l/2}q^\delta$ with $\delta$ the sum of the
twist directions in the corresponding suffix. Its $e$-degree is
the total curve multiplicity of that suffix. In particular
$0<e(\delta)\le d(\beta)$. Polynomial weights can raise the powers
of these factors through differentiation. The normalized sheaf and
residual pair coefficients lie in the coefficient field.
Take a common multiple $H_\beta$ of the finitely many resulting
denominators, with their powers. Putting the finite sum over this denominator
gives a Laurent polynomial $G_\beta$. For the vacuum the product is empty.
The increasing ordinary tail is PT, so
\[
                  H_\beta\,\PT^{K,T}(\X)_\beta=G_\beta
                  \quad\text{in the $e$-completion}.
\]
This constructs $F_\beta=G_\beta/H_\beta$. Each of its chosen
denominator directions stays positive for $L_\gamma$ with $\gamma$
large. The same expansions of the binomials therefore give the
starting series on the primary path.

\smallskip\noindent\emph{Keeping that denominator at the next wall.}
Fix an active primary wall $\gamma$. Lemma~\ref{lem:windows} gives
$\ker L_\gamma=\Z d$ with $e(d)>0$. Every twist direction of a wall
sheaf is a positive multiple of $d$. On a fixed output coset modulo
$\Z d$ the total $L_\gamma$-degree is fixed. Each factor has a lower
bound in this degree, by the same lemma, and there are at most
$d(\beta)$ sheaf factors. Hence each factor has an upper bound as
well. Using separate origins in the different curve classes adds the
constant $L_\gamma(b_{\beta_0}+\sum_i b_{\beta_i}-b_\beta)$, where
$\beta_0,\beta_i$ are the residual and sheaf curve classes. Only
finitely many such constants occur at bounded multiplicity.

These bounds leave finitely many residual charges at $h$ and finitely
many possible sheaf cosets modulo $\Z d$. On a sheaf coset of a
given curve class, the twist $d_i$ generates a subgroup of finite
index in $\Z d$. Thus there are finitely many normalized lists on
this output line, although the whole lattice can contain infinitely
many output lines. For $\gamma'$ on either side of $\gamma$,
\[
                    L_{\gamma'}(d)=e(d)(1-\gamma/\gamma').
\]
Its sign reverses. Lemma~\ref{lem:reciprocity} applies to the finite
sum on the line and gives opposite expansions there.

Let $U$ be the known chamber series and $V$ the series just across
the wall. We have $H_\beta U=G_\beta$. Applying
Lemma~\ref{lem:gluing} with direction $-d$ gives
$H_\beta V=G_\beta$. In particular, the passage through this wall
requires no common multiple of the denominators of all the lines.

Between walls the torsion conditions give the same coefficient array.
Multiplication by $H_\beta$ is a finite operation on that array, so
the identity persists in each intervening completion. There are only
finitely many primary walls, and their adjacent arrays are the two
secondary tails by Lemma~\ref{lem:windows}. Induction now carries the
identity to $L_\epsilon$. In a multi-regular class
Proposition~\ref{prop:ends} identifies the last array with BS.
Uniqueness follows by clearing denominators in the $e$-completion.
Changing the origin to $b'_\beta$ multiplies both expansions by
$q^{b_\beta-b'_\beta}$.
\end{proof}

\section{From pairs to reduced DT series}\label{sec:dt-normalizations}

Two changes of stability account for the denominators. On either
threefold, a Hilbert quotient has surjective section and a PT pair
allows a punctual cokernel. On $Y$, passing from PT to BS also
allows cokernels supported on contracted curves. We will show that
each change multiplies the series by a factor independent of the
uncontracted curve charge. The vacuum determines the punctual
factor; restricting to curve classes contracted by $f$ determines the other.

\begin{proposition}\label{prop:reduction-factors}
Assume the hypotheses of Theorem~\ref{thm:main} and that $X^T$ is
proper. In each multi-regular orbifold curve class,
$\mathrm{DT}_\beta(\mathcal X)=\mathrm{DT}_0(\mathcal X)
\mathrm{PT}_\beta(\mathcal X)$. On the resolution,
$\mathrm{DT}(Y)=\mathrm{DT}_{\rm exc}(Y)\mathrm{BS}(Y/X)$.
Here $\mathrm{DT}_{\rm exc}$ includes all charges of zero pushforward
curve class. The two products use their respective chamber completions.
\end{proposition}

\begin{proof}
Use the abelian category of diagrams $s:L_0\otimes\O\to F$, where
$L_0$ is a vector space and $F$ has proper interior support of
dimension at most one. Kernels and cokernels are taken componentwise.
Fix a class $v$ with source dimension $r=\dim L_0=1$. Each wall below
is defined by an additive degree $b$ with $b(v)=0$. Its central
objects have degree zero and all their subobjects have degree
at most zero. As for the curve wall, this central category is
abelian. The adjacent chambers prohibit a nonzero central diagram
with source zero, as a subobject in one chamber and a quotient in
the other. We identify those diagrams and bound their charges before
applying the wall formula.

\emph{The punctual wall on either threefold.}
Write $m,n$ for the linear and constant coefficients of the (modified,
on the orbifold) Hilbert polynomial of $F$. Put $b=-m+rm(v)$.
For $r=1$, test the subdiagram with the entire source and target
$\operatorname{im}s$. Its degree is $m(Q)$ for
$Q=\operatorname{coker}s$, so $Q$ must be punctual. Conversely, if
$Q$ is punctual every subdiagram with full source has degree zero,
and a source-free subdiagram has nonpositive degree. A source-free
central object is precisely a punctual sheaf. Excluding a punctual
quotient forces $Q=0$, the Hilbert condition. Excluding a punctual
subobject forces $F$ to be pure or zero, the PT condition.
Both are open. The central category is noetherian componentwise.
In a descending chain the source eventually stabilizes. Each target
from that stage contains the same section image with finite colength,
by the full-source test, also in higher source dimension. Hence the
chain terminates and the category has finite length.

If $m(v)\le D$, the bound on Hilbert quotients in the proof of
Lemma~\ref{lem:windows} gives $n(\mathcal O_C)\ge c_D$ for every
possible section image $\mathcal O_C$. Choose $c_D\le0$ to include
the zero image. Thus $n(Q)\le n(v)-c_D$. Projective Quot for the
section images and boundedness of punctual sheaves give bounded
families of central objects and finitely many possible charges of
their central factors. The additive function $n-(c_D-1)r$ is
positive on all the permitted nonzero charges.

\emph{The contracted walls on the resolution.}
Take a very ample line $H$ on the envelope of $Y$ and set
$m=H\cdot[F]$, $n=\chi(F)$ and $h=f^*A\cdot[F]$. A sheaf is
contracted when $h=0$, including sheaves of finite length. For rational $t\ge0$ give diagrams the following lexicographically
ordered degree:
\[
 b=\big(-h+rh(v),\, n-tm-r(n(v)-t m(v))\big).
\]
Let $\mathcal T_t$ consist of contracted sheaves whose quotients all
satisfy $n\ge tm$. For a diagram with source dimension one, every proper subobject
with full source leaves a source-free quotient whose target is a
quotient of $Q$. The two entries of $b$ therefore give
\[
 Q\in\mathcal T_t,\qquad
 n(G)\le t m(G)\quad\text{for every contracted subsheaf }G\subset F.
\]
In particular $F$ is pure or zero. For $r=0$ the wall consists of
pure contracted slope-semistable sheaves of slope $t=n/m$. The
strictly positive additive integer $m+r$ gives finite length.
The positive-multiplicity Harder--Narasimhan factors of $Q$ have
slopes at least $t$, and its punctual part has nonnegative length.
Their total $n$ is at most $n(v)-c_D$ and their total $m$ is at most
$D$. Ordinary boundedness for these finitely many semistable
polynomials and Quot boundedness for the section image therefore
bound $F$ and every residual charge.

For openness in a bounded family choose an integer $M$ greater than
$n(v)-c_D$ and than all $h^0(F)$. The tests just given are equivalent
to $n-tm-Mh\le0$ on subsheaves of $F$ and $n-tm-Mh\ge0$ on quotients
of $Q$: testing $Q$ itself forces $h(Q)=0$, and a noncontracted
subsheaf satisfies the first test strictly. A violating subsheaf $G$
has $0\le n(G)\le h^0(F)$. A violating quotient $B$ has
$n(v)-h^0(F)\le n(B)<tm(B)+Mh(B)$. Both $m$ and $h$ are bounded on
these subquotients, since a large multiple of $H$ minus an extension
of $f^*A$ is ample. Only finitely many Hilbert polynomials occur.
Relative Quot detects the failures by proper images, imposing for a
quotient of $Q$ the closed condition that the section map to it vanish.
Classes are locally constant on each Quot space. The same tests with
equality excluded give the adjacent chamber opens.

To identify the lower endpoint, let $\mathcal T_f$ consist of
contracted sheaves killed by $R^1f_*$. It is closed under quotients
and extensions because $f$ has relative dimension at most one. Every
contracted quotient $\mathcal O_C$ of $\mathcal O_Y$ belongs to
$\mathcal T_f$, since $R^1f_*\mathcal O_Y=0$. A contracted sheaf $B$
satisfies $H^1(B)=H^0(R^1f_*B)$, because its pushforwards have
finite support. Thus $\mathcal T_f\subset\mathcal T_0$. Conversely,
remove the maximal $\mathcal T_f$-subobject of $B\in\mathcal T_0$.
The quotient has no section, since its image would be a nonzero
$\mathcal O_C\in\mathcal T_f$. The quotient has nonnegative Euler
characteristic, so its $H^1$ also vanishes. It belongs to
$\mathcal T_f$ and must be zero. We have recovered
$\mathcal T_0=\mathcal T_f$ and $\mathcal T_t\subset\mathcal T_f$,
in the terminology of \cite[Prop.~18, Lem.~51]{BS}.

In the chamber on the lower side of $t=0$, a contracted subsheaf
of nonnegative slope is forbidden. If a map from a sheaf of
$\mathcal T_f$ to $F$ had nonzero image, that image would be a
contracted quotient in $\mathcal T_f$ and have nonnegative Euler
characteristic. Conversely, the maximal-slope factor of a contracted
subsheaf of nonnegative slope lies in $\mathcal T_0=\mathcal T_f$.
Thus this chamber requires $F\in\mathcal T_f^\perp$ and
$Q\in\mathcal T_f$, the BS conditions. At the other end, take
$t>n(v)-c_D$. Any positive-multiplicity cokernel would have
$n(Q)\ge t$, contrary to the bound. PT targets are bounded in this
charge, so for $t$ larger also than the common bound on $h^0(F)$
their contracted subsheaves pass the slope test. This chamber is PT. Each contracted factor extracted
on the path between the two has $1\le m\le D$ and
$0\le n\le n(v)-c_D$, the residual section image satisfying the
same lower Hilbert bound. At most $D$ factors occur, with finitely
many slopes and full charges, also in recursive wall contributions.

\emph{Why these walls carry the finite wall identity.}
The wall formula of Section~\ref{sec:finite-curve-wall} uses
obstruction theories on complexes. We must identify both the
diagram moduli and their extensions with the corresponding data for
cones. Let $I$ be the cone of a source-one diagram with section image
$\O_C$. It lies in a triangle $I_C[1]\to I\to Q$. In the punctual
case $H^1(Q)=0$ by dimension, and in the contracted case by
$Q\in\mathcal T_f$. Thus the reconstruction of the section in
Proposition~\ref{prop:ends} applies on both walls. Indeed, a
determinant-normalized deformation of $I$ has a projection to the
shifted source line off its closed-fibre target support $Z$.
To extend this projection uniquely requires two vanishings.
Depth gives $R\Gamma_Z R\mathcal Hom(I_C,\O)\in D^{\ge2}$, and
codimension and supported Serre duality give $\Ext^{1,2}(Q,\O)=0$,
using $H^1(Q)=0$ and the volume on the interior. Perfection passes
these vanishings through each small extension of the base. The
fibre of the extended projection is a flat sheaf by the fibre
criterion. Restoring the source line restores its scalar automorphisms.
This inverse on Artin tests makes the locally finitely presented
cone map formally \'etale. Its injectivity on geometric objects
with their stabilizers then makes it an open immersion. For a
source-free diagram the cone is already its target.

Let $B$ be a source-free wall factor. The same argument gives
$H^1(B)=0$, since a contracted semistable factor of slope $t\ge0$
lies in $\mathcal T_t\subset\mathcal T_f$. Therefore
$\Ext^1(B,\O)=\Ext^2(B,\O)=0$. In the order $(B,I)$ the triangle
$\O\to F\to I$ now identifies Hom and $\Ext^1$ with those for
$(B,F)$, the diagram groups. In the order $(I,B)$ the mapping
complex is the fibre of $\RHom(F,B)\to R\Gamma(B)$ in either category.
This identifies the extension spaces entering both brackets. Taking
cones also commutes with direct sum. Thus Theorem~\ref{thm:wall-obstruction}
supplies the compatible obstruction morphisms required on the
permitted sums.

Boundedness gives a common twist $k$ making all central factors and
central subquotients regular. The functor
\[
 L_0\ \oplus\ H^0\big(\pi_*(V^\vee\otimes F)(k)\big)
\]
is faithful by generating evaluation, and exact in families on these
sequences by regularity and base change. Framed subobject tests are
open: use relative Quot for the target and Grassmannians for source
and framing subspaces, with closed incidence tests for both arrows.
There are finitely many possible central charges; in a semistable
fibre a degree-zero subobject and quotient are automatically central.
This gives proper incidence projections and the required opens.
The based presentations for the corresponding open of complexes are
those of Proposition~\ref{prop:wall-frames} when $\kappa\ne1$.

For the reduced DT walls enlarge the support bound by
$(X^T)_{\rm red}$. A finite invariant set consists of fixed points
since $T$ is connected. An invariant point on $Y$, or an invariant
contracted curve there, maps to $X^T$. An invariant noncontracted
curve of bounded $H$-degree has image of bounded $A$-degree, by the
ample comparison above. On the orbifold use the inverse image by
$\pi$ of $P_{D'}\cup (X^T)_{\rm red}$ for the resulting bound $D'$.
On $Y$ use $f^{-1}(P_{D'}\cup (X^T)_{\rm red})$, projective over
that union. The extra
hypothesis on $X^T$ makes this union projective in the interior.
A power of its ideal kills each generic wall sheaf in question,
including a punctual sheaf over a nonconstant field-valued point.
Projective semistable replacement for sheaves on that thickening
therefore gives a model of the specified generic sheaf. The same
support bound and projective stable-pair moduli give proper PT
fixed endpoints on both sides.

On a punctual wall the curve multiplicity is unchanged when a wall
sheaf is removed. Use instead the additive size
$\ell=n-(c_D-1)r$ for the fixed bound $D$. It is at least one for
a permissible source-one central object, and on a punctual sheaf it
is the positive modified length. A nonzero extraction thus decreases
$\ell$ strictly. Starting with the PT models at each residual charge
gives weak models and then models in the Hilbert chamber by
Proposition~\ref{prop:mixed-reduction}. For its framed slope and
termination arguments use $\ell$ in place of $r+d$. On a contracted
wall the size is $m+r$ and a nonzero extraction decreases $m$.
Induct on $m$ and cross the finite list of slopes from PT to BS.

Here the modifications are of coherent diagrams. A persistent
destabilizer gives isomorphisms on both successive special factors
by the splitting in Proposition~\ref{prop:mixed-reduction}. The
source spaces, target sheaves, vertex spaces and arrows of the
resulting flat formal quotients algebraize componentwise. This
argument also works for punctual sheaves. For a prescribed subdiagram
in a given central family, relative Quot of its target sheaf and the
Grassmannians of the source and vertex spaces extend the quotient
and subspaces inside that family. Incidence is closed, and equality
of the wall degree forces both ends to remain central. This gives
the open finite-type stability loci. The stable-model uniqueness and
closed fixed-space tests of Proposition~\ref{prop:mixed-reduction}
now apply to the two geometric and mixed localization assumptions
listed in Section~\ref{sec:finite-curve-wall}.

For $\kappa\ne1$ these checks put the diagram walls in the setting
of \cite[Thms.~5.2.7, 5.2.9]{KLT}. In the proof of
Theorem~\ref{thm:finite-curve-wall} replace the rank magnitude of a
complex by the source dimension of a diagram. A proper splitting
of a source-one class still has a unique source-one term, so the
simple-type formula \cite[Prop.~6.1.2]{KLT} has the same ordered
brackets. For $\kappa=1$ the open cone stacks and bounded sheaf
factors give the numerical Hall argument of Section~\ref{sec:numerical}.
The sheaf coefficient in either calculation depends only on the
sheaf charge at this wall: use framing independence in the first
case and the sheaf-stack logarithm in the second.

\emph{Evaluation on the vacuum.}
Passing from DT to PT changes the prohibition from a punctual
quotient to a punctual subobject. This is the right-bracket order
of \cite[Prop.~6.1.2]{KLT}, or its numerical counterpart.
Rigidity at the unit \cite[Prop.~2.3.12]{KLT} gives weight
$[\chi(I,a)]_\kappa$ for a punctual charge $a$.
Since $[I]=[F]-[\O]$, the desired argument $-\chi(a)$ follows
once $\chi(F,a)=0$. The inverse transform of a punctual sheaf is supported
over finitely many coarse points, with fibres of dimension at most one.
Multi-regularity supplies a representative in $N_{\le1,c}(Y)$ of the
numerical class of $\Psi F$. Both Chern characters therefore start in
codimension two for this Euler calculation. Their product has zero
threefold integral by Riemann--Roch. This uses only the class of $\Psi F$,
so it also applies after removing any of the punctual letters. Hence each bracket depends only
on its new punctual charge. The wall acts by multiplication by a
single series, the exponential of
$\sum_{a\ne0}[-\chi(a)]_\kappa J(a)q^a$. Positive modified length
makes this operation coefficientwise finite. Its action in curve
degree zero sends $\mathrm{DT}_0$ to $\mathrm{PT}_0=1$, so the
multiplier is $\mathrm{DT}_0^{-1}$.

Going from BS to PT reverses the prohibition at each contracted
wall, from a subobject to a quotient. The new factor acts on the
left. Now the argument is $\chi(a,I)=\chi(a,F)-\chi(a,\O)=\chi(a)$
by the codimension calculation on $Y$ and threefold Serre duality. The finite ordered wall product therefore gives
$\mathrm{PT}(Y)=C_f\,\mathrm{BS}(Y/X)$ for a series $C_f$ supported
in contracted degree. A BS pair of contracted degree has both its
section image and its cokernel in $\mathcal T_f$; its target is also
in $\mathcal T_f^\perp$, so it is zero. Since every effective target
has $h\ge0$, restricting the product to $h=0$ gives
$C_f=\mathrm{PT}_{\rm exc}$. The smooth punctual identity restricts
to $h=0$ as well. It gives
$\mathrm{DT}_0(Y)\mathrm{PT}_{\rm exc}(Y)=\mathrm{DT}_{\rm exc}(Y)$.

For the stated inverses, a nonzero contracted Hilbert or PT target
$F$ lies in $\mathcal T_f$ by its section sequence. Its McKay
transform is a nonzero punctual sheaf, so $e(\Phi F)>0$, while
$\omega\cdot\operatorname{ch}_2(F)\ge0$. Here we used $\mathcal T_f=\Psi(\Coh_0(\X))\cap\Coh(Y)$
\cite[Lem.~9.8, (9.4)]{BCR}. A bound on $L_\epsilon$
therefore bounds the modified punctual length, leaving only finitely
many charges. The vacuum contributes one. On the orbifold the same
inversion uses positive modified punctual length directly. These
arguments apply to both the signed quantum integer and the numerical
wall weight of Section~\ref{sec:numerical}, and prove the two identities.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Theorem~\ref{thm:core} turns the PT fixed-locus hypothesis into a
projective support for invariant curves of each bounded degree.
Suppose first that $\kappa\ne1$. The threefold must have boundary in
its projective envelope. Otherwise a connected torus would act
trivially on canonical sections, by the cohomology and duality
argument in Theorem~\ref{thm:wall-obstruction}. Choose a pole-clearing
divisor containing the boundary. Theorem~\ref{thm:wall-obstruction}
and Propositions~\ref{prop:wall-frames}--\ref{prop:wall-root} now
supply the obstruction morphisms, framings and roots. The bounded loci
of Lemmas~\ref{lem:stability}--\ref{lem:windows} and the reduction
over a trait in Section~\ref{sec:mixed-proper} give the fixed-locus
hypotheses for Theorem~\ref{thm:finite-curve-wall}. When $\kappa=1$,
Section~\ref{sec:numerical} instead gives the finite numerical identity
over $\Q$ and \eqref{eq:cy-primary} identifies its endpoint counts.

In either case the sheaf coefficients are invariant under coarse twist.
The charge bounds of Lemma~\ref{lem:windows} therefore permit
Proposition~\ref{prop:rational} to sum the finite identities. The
upper endpoint is PT in every curve class. Multi-regularity identifies
the lower endpoint with BS by Proposition~\ref{prop:ends}.
With $X^T$ also proper, Proposition~\ref{prop:reduction-factors}
identifies the two expansions with the stated reduced DT series.

\end{proof}

\section{Proper endpoints and two expansions on the conifold}\label{sec:applications}

\begin{corollary}\label{cor:affine-base}
Suppose the coarse space admits a projective $T$-equivariant morphism $p:X\to A$ to an affine variety and $A^T$ has finitely many closed points. Then the fixed schemes of all orbifold PT moduli spaces are proper, and $X^T$ is proper.
\end{corollary}
\begin{proof}
Every regular function on a complete integral curve is constant.
Its image in $A$ is therefore a point, fixed by $T$ when the curve
is invariant. The inverse image $p^{-1}((A^T)_{\rm red})$ is
projective because $p$ is projective and $(A^T)_{\rm red}$ is finite.
It contains the invariant curves in every degree, so
Theorem~\ref{thm:core} gives PT properness. It also contains
$(X^T)_{\rm red}$ as a closed subset, which gives properness of $X^T$.
\end{proof}

\subsection{A slice with opposite Laurent tails}
On a single slice of the charge lattice we can compute both pair
spaces and their characters without wall crossing. We use the
coordinates of \cite[App.~A, Prop.~A.2 and Cor.~A.3]{BCR},
where BCR compute the corresponding numerical DT series. Consider the fibrewise sign involution on the resolved conifold. The orbifold and its McKay resolution are
\[
 \X=\big[\operatorname{Tot}_{\mathbb P^1}(\O(-1)^{\oplus2})/\mu_2\big],
 \qquad Y=\operatorname{Tot}_S K_S,
 \qquad S=\mathbb P^1\times\mathbb P^1.
\]
The stack is smooth, with nonfree locus the zero section. The coarse singularities are transverse $A_1$ and the resolution contracts the vertical ruling of $S$. The torus $T=(\C^*)^2$ scales the two summands with characters $a,b$. The universal cluster defining McKay is equivariant, and the anticanonical character is $s=ab$. The resolution of the affine quadratic cone is the incidence variety
of a matrix and a line containing its columns. The sign involution
negates both columns and preserves the line. The closed incidence
embedding in the product with $\mathbb P^1$ thus descends under the
finite quotient, giving a projective morphism from the coarse
conifold quotient to its affine contraction. Diagonal scaling contracts the affine base to its vertex. Corollary~\ref{cor:affine-base} applies although $X^T$ contains an entire $\mathbb P^1$.

For an orbifold curve sheaf, push the sheaf on the cover down to the base line, retaining its even and odd summands $B_+,B_-$. The projection is affine and proper on the support, hence finite there. Write $(h_+,h_-;m,n)$ for the ranks and Euler characteristics of $B_+,B_-$. On $Y$ let $H,V$ denote horizontal and vertical ruling classes. A sheaf of class $hH+kV$ and Euler characteristic $m$ has McKay charge $(h,h;m,m+h+k)$. Indeed the images of $\O_H(-1),\O_V(-1),\O_p$ have charges $(1,1;0,1),(0,0;0,1),(0,0;1,1)$, respectively \cite[App.~A, before Prop.~A.2]{BCR}.

Fix the multi-regular curve class $(h_+,h_-)=(2,2)$ and take the coefficient with $n=4$, using $x$ for the even Euler characteristic $m$. In these coordinates the resolution fibre degree is $k=2-m$. The positive $m$ direction at fixed $n$ is the class $c$ of an
even point. Subtracting the charge of $\O_V(-1)$ from that of
$\O_p$ shows that $\operatorname{ch}_2(\Psi c)=-V$. Thus
$e(c)>0$ whereas $L_\epsilon(c)=e(c)-\omega\cdot V/\epsilon<0$
for small $\epsilon$. This identifies the two expansion orders on the
slice before computing either series. Put $u=s^{1/2}$.
\begin{proposition}\label{prop:conifold-slice}
The indicated slices of the PT and BS series are the expansions at $x=0$ and $x=\infty$, respectively, of
\begin{equation}\label{eq:conifold-slice}
 R(x)=\frac{(u^2+1+u^{-2})x^4}{(1+u^3x)(1+u^{-3}x)}.
\end{equation}
In particular the orbifold series starts in degree $m=4$, whereas $m=2$ is the highest degree on the resolution.
\end{proposition}
\begin{proof}
\emph{The orbifold.} The orbifold pair gives a $\mathbb Z/2$-graded module over $\operatorname{Sym}(U\otimes\O(1))$, where $U$ indexes the two odd generators, with section $v\in H^0(B_+)$. Both $B_\pm$ are vector bundles since base torsion is a punctual submodule and the target is pure. At the generic point $v$ generates the module. Since $B_-$ has rank two, two odd monomials applied to $v$
are linearly independent at the generic point. They give a generically injective map $\O(j_1)\oplus\O(j_2)\to B_-$ for positive odd $j_i$. Since $\deg B_-=n-2=2$, the determinant forces $j_1=j_2=1$ and makes the degree-one map $U\otimes\O(1)\to B_-$ an isomorphism. Cubics applied to $v$ vanish by degree. After this identification the generators act on $B_+$ by a map $B_+\to\operatorname{End}(U)\otimes\O$ taking $v$ to the identity. Half its trace splits $B_+=\O v\oplus L$. Quadratic products of $v$ are killed by both generators and hence lie in $L$; they span $L$ generically, since $v$ generates generically and cubics vanish. Thus $\operatorname{Sym}^2 U\otimes\O(2)\to L$ is nonzero, and $\deg L=m-2\ge2$. Multiplication kills all of $L$ as $\operatorname{Hom}(L,\O)=0$.

Conversely $\dim\operatorname{Sym}^2 U=3$, so the quadratic
map is a triple of degree $d=m-4$ binary forms. Any nonzero triple
gives a pure, generically cyclic module. The common zeros account for
its punctual cokernel. Modulo rescaling $L$ this is a projective space
of dimension $3(d+1)-1$. To obtain the scheme as well as its closed
points, observe that in a flat family the finite pushforwards are relatively flat with vector bundle fibres and hence are vector bundles. The degree-one isomorphism and trace splitting persist over the base. A relative line of degree $m-2$ is $\O(m-2)$ tensored by a line from the base, by evaluation after twisting to degree zero. This gives the same Hom vanishings over nonreduced bases and identifies the functor of triples up to a scalar with projective space.

\smallskip\noindent\emph{The resolution.} On the resolution the same projective spaces occur in the reverse order. For a BS pair write $\O_W$ for the image of the section, of class $2H+k'V$, and $Q$ for its cokernel. We have $[Q]_1=vV$ with $v\ge0$ and $\chi(Q)\ge0$ since $Rf_*Q$ is a punctual sheaf. Every complete integral curve in $Y$ lies in $S$: its projection to $S$ is nonconstant and the tautological section on its normalization is a section of a line bundle of strictly negative degree. The section image is a subsheaf of the pure target, so it has
no isolated point components. It is therefore supported set-theoretically
on $S$. To test for a thickening normal to $S$, filter $\O_W$ by powers
of the ideal of $S$. Each graded piece is a quotient of $K_S^{-j}$, of the form $\O_{Z_j}\otimes K_S^{-j}$. If the divisorial part of $Z_j$ is $D_j$ of class $a_jH+b_jV$, the map $\O_{Z_j}\to\O_{D_j}$ has finite-length kernel by taking the double dual of the ideal on $S$. The divisor sequence gives
\[
 \chi(\O_{D_j}\otimes K_S^{-j})=a_j+b_j-a_jb_j+2j(a_j+b_j).
\]
Here $\sum a_j=2$, $\sum b_j=k'$ and all these integers are nonnegative. Since $\sum a_jb_j\le2k'$, we obtain $\chi(\O_W)\ge2-k'$. Hence $n(F)=2+k'+v+\chi(\O_W)+\chi(Q)\ge4$. Equality forces $v=\chi(Q)=0$, so $Q=0$. It also forces all positive filtration layers and all finite-length errors to vanish. Thus $W$ is a divisor $D\in|2H+kV|$, with $k=k'=2-m$.

Every such divisor gives a BS pair. Remove from $D$ its entire vertical part $V'$ to obtain $D'$. Any subsheaf of $\O_D$ on contracted fibres lies in $\O_{V'}(-D')$, by purity of $\O_{D'}$. Writing $V'=B\times\mathbb P^1$ for a finite divisor $B$ on the base, projection onto the second factor sends $\O_{V'}(-D')$ to $\O(-2)^{\oplus\ell(B)}$. A subsheaf of rank $l>0$ in this bundle has degree at most
$-2l$ by taking determinants, hence has negative Euler characteristic. An image of a sheaf in $\mathcal T_f$ would have vanishing $R^1 f_*$, by the fibre dimension bound, and hence nonnegative Euler characteristic. This proves the BS orthogonality. Surjectivity of the pair section on all fibres implies surjectivity in families. The BS space is therefore an open Hilbert locus. The complete linear system $|2H+kV|\cong\mathbb P^{3k+2}$ embeds in it as a closed subscheme containing all closed points. To exclude infinitesimal thickenings of this Hilbert locus, use
the normal sequence for $D\subset S\subset Y$. Its first term is
$\O_D(D)$, with $h^0=3k+2$ by the divisor sequence and $H^1(\O_S)=0$.
The last term is $K_S|_D$, with $H^0=0$ since $H^0(K_S)=0$ and
$H^1(K_S(-D))=H^1(\O_S(D))^*=0$. Thus the Hilbert tangent
dimension equals the dimension of the linear system at every closed
point. The locus is regular and the closed embedding is an isomorphism. For $k>0$ the product $\mathbb P^2\times\mathbb P^k$ in the proof of \cite[Prop.~A.2]{BCR} parametrizes the divisors which split into the two rulings. It has the Euler characteristic of the full system, $3(k+1)$, but the index below uses the Hodge groups of the full system.

\smallskip\noindent\emph{The virtual characters.} On either smooth projective pair space $M=\mathbb P^j$, symmetry gives obstruction bundle $s\Omega_M$ and determinant root $u^j K_M$. Thus its index is $\chi(M,u^j K_M\otimes\lambda_{-1}(s^{-1}T_M))$. Using $K_M\otimes\bigwedge^i T_M=\Omega_M^{j-i}$ and the Hodge groups of projective space gives
\[
 H_j=(-1)^j\sum_{i=0}^j u^{j-2i}.
\]
The nonzero Hodge groups are trivial torus representations since powers of the hyperplane class generate them.

The two series are therefore
\[
 x^4\sum_{d\ge0}H_{3d+2}x^d,
 \qquad x^2\sum_{k\ge0}H_{3k+2}x^{-k}.
\]
To check the numerator from either end, put $c_d=H_{3d+2}$ and
$A=u^3+u^{-3}$. The character formula gives $c_0=u^2+1+u^{-2}$ and
$c_1=-Ac_0$. Its two exponential terms have successive ratios
$-u^3$ and $-u^{-3}$, so $c_{d+2}+Ac_{d+1}+c_d=0$. Multiplication
of the first series by $1+Ax+x^2$ leaves $c_0x^4$. On the second
series use $1+Ax+x^2=x^2(1+Ax^{-1}+x^{-2})$ to obtain precisely
the same numerator. The recurrence holds in the Laurent polynomial ring, so it also
holds at $u=1$. The common function then becomes $3x^4/(1+x)^2$,
recovering both signed numerical expansions of \cite[Cor.~A.3]{BCR}.
\end{proof}

\bibliographystyle{amsplain}
\bibliography{references}
\end{document}